\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[margin=28mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,booktabs,array,graphicx,longtable,xcolor,microtype}
\microtypesetup{expansion=false}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdfauthor={Li Haoye},pdftitle={Hurwitz generation of the finite simple groups F4(q)}}
\allowdisplaybreaks[3]
\newcommand{\F}{\mathbb F}

\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\diag}{diag}

\title[Hurwitz generation in type \(F_4\)]{Hurwitz generation of the finite simple groups \(F_4(q)\)}
\author{Li Haoye}
\date{}
\newtheorem{theorem}{Theorem}
\begin{document}
\begin{abstract}
The split finite simple group \(F_4(q)\) is a Hurwitz group precisely when
\(q\) is odd or a positive power of eight. In even characteristic we use a smooth
point over the field of eight elements to construct a curve of generating pairs.
In odd characteristic we fix an element of order three on a lattice of rank
\(27\) and vary an anti-symplectic involution in dimension six. The relation
of order seven holds identically on a double cover of the parameter line.
For the family in characteristic at least five, a rank-two compression
and a spanning test prove absolute irreducibility in dimension \(26\).
One word detects the field of definition through its trace, and six tests on
its powers exclude the remaining finite exceptions. In characteristic seven
we also compare the characteristic polynomials of that word and its
square in dimension \(27\) to exclude a subgroup of type \(G_2\). In characteristic three we transfer word traces
between two lattices and work on a quotient of dimension \(25\). We describe
the finite calculations that complement the point counts.
\end{abstract}
\maketitle

\section{The question and the answer}\label{intro}
For a finite group \(G\) we ask whether there are \(X,Y\in G\) with
\[
 |X|=2,\qquad |Y|=3,\qquad |XY|=7,\qquad \langle X,Y\rangle=G.
\]
Such a pair makes \(G\) a Hurwitz group. The conjugacy classes of the
three elements constrain their individual spectra. Even knowing all three
spectra, however, does not tell us whether the elements have a common invariant
subspace. There is also a field problem. Both elements must lie in the same
copy of the group over the given field, and they must generate more than
a conjugate of a subfield group.

\begin{theorem}\label{main}
Let \(q=p^f\) with \(p\) prime and \(f\ge1\). Then \(F_4(q)\) is a Hurwitz
group if and only if \(p\ne2\) or \(3\mid f\).
\end{theorem}

We mean the split group throughout. The root and weight lattices agree,
so the simply connected and adjoint forms coincide. There is no choice of
a central lift. The theorem makes no assertion about the Ree groups.
We use repeatedly that a pair satisfying the three power relations generates
a perfect group. In the abelianization the order of the product divides
both six and seven, and then the two generators are inverse elements of
coprime orders. Also, in any nontrivial image the three orders are exact.

Pierro \cite[Theorem 5]{Pi} proved existence for \(q=3,5,7\), and also
treated \(q=8\). His fixed-space restrictions give the obstruction in even
characteristic. We use those restrictions, give an explicit eight-element
field example suitable for deformation, and obtain the remaining positive
cases by the following constructions.
\begin{itemize}
\item In Section~2 we vary an involution in eleven commuting root groups.
Two actions of degree \(26\) distinguish the subfield and twisted subgroups.
The generic argument uses a curve over \(\F_8\). We give separate certificates
over \(\F_8,\F_{64}\) and over the next thirty relevant fields.
\item Section~3 constructs both generators in one basis. Lemma~F separates
the six-dimensional calculation from the subgroup test. Section~4 explains
a rationality issue for one order-seven class and gives a pair over \(\F_{11}\).
\item Sections~5--7 use a single quadratic extension of a rational function
field. We work with polynomial minors to count the parameters that may fail
the subgroup test. The exact rational functions are in Appendix~\ref{coefs}.
\item In characteristic three the change of basis used in Lemma~F can
be singular on reduction. Section~8 proves that suitable traces can still
be computed on a different lattice and uses them to detect generation.
\end{itemize}
Unless an action on rows is specified, we use columns. Words are multiplied
in the displayed order. Binary encodings of words are local to each
construction. Absolute irreducibility means irreducibility after extending
scalars to an algebraic closure. Coefficient lists start with the constant term.

\section{The split group in characteristic two}\label{sec:even}
\subsection{The necessary condition and the strategy}

\noindent\textbf{Proposition E.1.}
Let \(q=2^f\), \(f\geq 1\). The split group \(G=F_4(q)\) admits a Hurwitz pair if and only if \(3\mid f\).

\smallskip
\noindent\emph{Necessity.}
Suppose that \(x,y\) form such a pair and put \(z=xy\). Use the classes and the application of Scott's inequality in \cite[\S1.1, Table 1 and Lemma 6]{Pi}. On the adjoint module of dimension 52, the fixed dimensions of \(x,y,z^{-1}\) sum to at most 52. We verify the two vanishing assertions needed here in the next subsection. The lower bounds for the three terms are \(28,16,8\), respectively. Thus all three are attained and the only possibility, up to taking powers within the indicated classes, is
\[
  (A_1+\widetilde A_1,\,3C,\,7O).
\]
In the minimal module of dimension 26 the fixed dimension of \(7O\) is four. If \(3\nmid f\), the order of \(q\) modulo seven is three. As \(z\) is semisimple, the other 22 eigenvalues fall into Frobenius orbits of size three, with equal multiplicities within each orbit. But \(3\nmid 22\).

\smallskip
\noindent\emph{Sufficiency.}
Pierro \cite[Lemmas 26 and 35]{Pi} already proved existence over the field of eight elements. Extending scalars on that example would leave every word inside the same subgroup. Instead, we keep the element of order three fixed and vary the involution in a product of eleven commuting root groups. Our pair over the field of eight elements will supply a smooth point of a curve. On this curve a word trace detects the field of definition, and a second trace of the same word excludes the large Ree subgroups. The resulting point count applies to multiples of three from \(f=99\) on. Word orders handle \(f=3,6\). For \(f=9,12,\ldots,96\) we give finite certificates using the same two modules as in the curve argument.

\subsection{Eleven parameters and two modules of dimension 26}\label{sec:e-roots}

Write \(V\) for the adjoint module of the split algebraic group \(\mathbf G\). In doubled orthogonal coordinates the roots \(\Phi\) are the integral vectors of squared length 4 or 8 in dimension four. Choose simple roots
\[
\begin{array}{ll}
a_1=(0,2,-2,0), & a_2=(0,0,2,-2),\\
a_3=(0,0,0,2), & a_4=(1,-1,-1,-1).
\end{array}
\]
The label of \(s=(i,j,k,l)\) consists of its simple-root coefficients
\[
  ((i+j)/2,\ (2i+j+k)/2,\ (3i+j+k+l)/2,\ i).
\]
Order positive roots by increasing height, breaking ties lexicographically on the coefficients read from the fourth to the first. Let \(S\) consist of the positive short roots in this order, followed by their negatives in the corresponding order. The Chevalley basis consists of the \(e_s\) and the simple coroots \(H_i\). For row actions we write a column representation \(\rho\) as \(\rho(g^{-1})^{\mathsf T}\). Words multiply from left to right, and here root elements are self-inverse.

For the root element \(U_r(t)\), reduction of the divided-power formula in \cite[proof of Lemma 6, scan p.~16]{St} gives the following rows. If \(s\ne\pm r\) put \(p=\max\{j\geq0:s-jr\in\Phi\}\). Then
\[
 e_sU_r(t)=e_s+\sum_{\substack{j\geq1\\ s+jr\in\Phi}}
     \binom{p+j}{j}t^j e_{s+jr}.
\]
The row \(e_r\) is fixed. If \(s=-r=\sum_i b_i a_i\), then
\[
 e_sU_r(t)=e_s+t\sum_i b_i\frac{(a_i,a_i)}{(s,s)}H_i+t^2e_r .
\]
Also \(H_iU_r(t)=H_i+t\langle r,a_i^\vee\rangle e_r\). Compute the indicated integral coefficients before reducing modulo two.

\smallskip
\noindent\emph{The two fixed spaces in Scott's inequality.}
For \(v\in V^G\), the toral part of \(v(U_r(1)-I)\) is the coefficient of \(e_{-r}\) in \(v\) times \(H_{-r}\). Every coroot is primitive in the coroot lattice, being the image of a simple coroot by an integral unimodular Weyl transformation. Thus \(H_{-r}\ne0\) modulo two and all root coordinates of \(v\) vanish. Taking \(r\) successively equal to the simple roots now kills the toral part, since the Cartan determinant is one. If \(\ell\in(V^*)^G\), then \(\ell\) kills
\(H_i(U_r(1)-I)=\langle r,a_i^\vee\rangle e_r\).
Primitivity in the root lattice and invertibility of the Cartan matrix modulo two imply that some such pairing is odd for each \(r\). So \(\ell\) kills every root row. Evaluation on \(e_{-a_i}(U_{a_i}(1)-I)\) then gives \(\ell(H_i)=0\) for all \(i\). Hence Scott's inequality (L.~L. Scott, \emph{Matrices and cohomology}, Thm.~1) gives
\[
 \dim V^x+\dim V^y+\dim V^{z^{-1}}
 \leq \dim V+\dim V^G+\dim(V^*)^G=52.
\]

The short root rows and \(H_3,H_4\) span a submodule \(A\). Indeed, a contribution from a short to a long root row can only come from a sum of orthogonal short roots, where the backward string has length one and the first coefficient is two. The coefficients of \(H_1,H_2\) in the coroot of a short root are even. So are the pairings of a long root with \(a_3^\vee,a_4^\vee\). Put \(B=V/A\). Both modules have dimension 26. The action on \(A\) is faithful on \(G\), by simplicity and the nontrivial root action.

\smallskip
\noindent\textbf{Lemma E.2.}
For \(s=\sum_i b_i a_i\) set
\[
 \phi(s)=\sum_i b_i\frac{(a_i,a_i)}{(s,s)}a_{5-i},\qquad
 \epsilon_s=\begin{cases}2 & s\text{ short},\\1 & s\text{ long}.\end{cases}
\]
Use the ordered basis \(e_s\) for \(s\in S\), followed by \(H_3,H_4\), in \(A\). In \(B\) use the images of \(e_{\phi(s)}\) for \(s\in S\), followed by the images of \(H_2,H_1\). Let \(F_2\) be the squaring Frobenius and \(\tau\) the special isogeny \(U_s(t)\mapsto U_{\phi(s)}(t^{\epsilon_s})\). Then
\[
 \tau^2=F_2,\qquad B(g)=A(\tau(g)).
\]

\begin{proof}
The coroot system identifies with the root system by reversing the simple nodes. Thus \(\phi\) interchanges root lengths and squares to the identity. For the isogeny see \cite[scan pp.~163--164]{St}. Applying it twice squares the parameters.

Here is a finite polynomial check of the second equality with these exact bases. For every \(r\in\{-2,-1,0,1,2\}^4\) of squared length 4 or 8, form the 52 rows above in the basis of \(A\) followed by the chosen lifts from \(B\). Subtract the top left block of the similarly constructed \(U_{\phi(r)}(t^{\epsilon_r})\) from the bottom right block of \(U_r(t)\). Let \(t\) run over the eight binary polynomials of degree less than three modulo \(u^3+u+1\). For each of the 48 roots all eight differences vanish, as does the top right block of \(U_r(t)\). The two sides have degrees at most two and four respectively, proving equality as polynomials. The root groups generate, so the equality holds for all elements. This argument requires no splitting of \(V\).
\end{proof}

Take \(r_1,\ldots,r_{11}\) in the following order of labels:
\[
 1000,\ 1100,\ 1110,\ 1120,\ 1111,\ 1220,\ 1121,\ 1221,\ 1231,\ 1232,\ 2342 .
\]
Set
\[
 x(t)=\prod_{j=1}^{11}U_{r_j}(t_j),\quad
 n_i=U_{a_i}(1)U_{-a_i}(1)U_{a_i}(1),\qquad y=(n_1n_2n_3n_4)^4.
\]
Checking the pairwise sums shows that a sum which is a root is always the sum of two orthogonal short roots. The sole commutator term then has coefficient two. Hence the eleven root groups commute and \(x(t)^2=1\). The split torus has trivial rational points over \(\mathbb F_2\), so the standard representatives in the normalizer have the orders of their Weyl elements. The Coxeter element has order twelve, whence \(y\) has order three.

Write \(X=A(x(t)),Y=A(y),Z=XY\), with subscript \(B\) for the other module. Binary letters 0 and 1 mean \(xy\) and \(xy^2\). In particular the word 01 gives both traces
\[
 w=xyxy^2,\qquad h=\operatorname{tr}(Z^2Y),\qquad b=\operatorname{tr}(Z_B^2Y_B).
\]
Encode elements of binary fields by integers, bit \(i\) being the coefficient of \(u^i\) with the constant term in the least significant bit.

\subsection{Two generation tests}

We use \cite[Thm.~1.1, Tables 1 and 8, pp.~6 and 67]{Cr}, including the author's \href{https://web.mat.bham.ac.uk/D.A.Craven/docs/papers/maxf4e62307errata.pdf}{corrections (i) and (ii)}. Suppose \(3\mid f\). Since we take the finite simple group itself, the novelty entries of Table 8 requiring an external graph automorphism do not occur. Put \(d_i=q^i-1\). In each remaining type every prime divisor of the order other than two and three divides the middle entry below. The last column gives the dimension of an invariant Lie subalgebra of \(V\) where applicable.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Maximal subgroup type & Sources of primes & Dimension\\
\midrule
End-node parabolic & \(d_1d_2d_4d_6\) &37\\
Internal-node parabolic & \(d_1d_2^2d_3\) &32\\
Two types of \(\mathrm{Sp}_8(q)\) & \(d_2d_4d_6d_8\) &36\\
\(\mathrm{P}\Omega_8^+(q).S_3\) & \(d_2d_4^2d_6\) &28\\
Normalizers of \(A_2\widetilde A_2\), both types & \(d_2^2(q^3\mp1)^2\) &16\\
\({}^3D_4(q).3\) & \(d_2d_6(q^8+q^4+1)\) &28\\
\({}^2F_4(q)\), \(f\) odd & \(d_1(q^3+1)d_4(q^6+1)\) &\\
\(F_4(2^e)\), \(e\mid f,\ e<f\) & \(\prod_{i\in\{2,6,8,12\}}(2^{ei}-1)\) &\\
\bottomrule
\end{tabular}
\end{center}
The algebraic parabolics have dimension \(4+24\) plus the number of positive Levi roots, nine or four. For the other rows with dimensions, use \cite[p.~64]{Cr} and \cite[main theorem p.~297 and Table 5.1 p.~322]{LSS}. For the connected reductive group \(\mathbf D\) with the appropriate rational structure these give \(N_G(\mathbf D(\mathbb F_q))=N_G(\mathbf D)\). Thus the entire normalizer, including the component group, preserves \(\operatorname{Lie}\mathbf D\). Over the algebraic closure the types are \(B_4\) or \(C_4\), \(D_4\), and \(A_2+\widetilde A_2\) of dimensions \(36,28,16\). Both triality and split orthogonal groups use \(D_4\). This applies to every class of each type.

Table 1 of \cite{Cr} has no further entry for \(3\mid f,\ f\ge6\). For \(q=8\) one must also include \(\mathrm{PSL}_2(27)\). The last row has conditions \(p\ne3,\ p\equiv\pm2,\pm3\bmod7,\ q=p^3\), which allow \(p=2\). Its order is
\[
 27(27^2-1)/2=9828=2^2\cdot3^3\cdot7\cdot13 .
\]

\noindent\textbf{Lemma E.3.}
If \(3\mid f\) and \(|H|\), for \(H\le G\), has prime divisors \(r,s\) such that
\(\operatorname{ord}_r(2)=8f\) and \(\operatorname{ord}_s(2)=12f\), then \(H=G\).
\begin{proof}
Both primes exceed three, and \(q\) has orders 8 and 12 respectively. The first five rows lack \(s\). In the triality row, \(q^8+q^4+1\) divides \(q^{12}-1\), and \(8\nmid12\), so \(r\) is absent. All factors in the Ree row divide \(q^{12}-1\), again excluding \(r\). In the subfield row \(ei<12f\), excluding \(s\). None of the odd prime divisors in the extra case at eight gives order 24 or 36. No maximal subgroup can contain \(H\).
\end{proof}

\noindent\textbf{Lemma E.4.}
Let \(3\mid f,\ f\ge6\). Suppose \(H\le G\) acts absolutely irreducibly on both \(A,B\). If for some \(w\in H\) the traces \(h=\operatorname{tr}A(w)\) and \(b=\operatorname{tr}B(w)\) satisfy
\[
 [\mathbb F_2(h):\mathbb F_2]=f,\qquad
 f=2m+1\ \Longrightarrow\ h\ne b^{2^m},
\]
then \(H=G\).
\begin{proof}
Over the algebraic closure an invariant subspace intersects \(A\) in dimension zero or 26, and has image in \(B\) of dimension zero or 26. Thus a nonzero proper subspace has dimension 26, excluding all the entries with dimensions in the last column. The module \(A\) is defined over the prime field, so traces on a subfield subgroup belong to that subfield, contrary to the degree condition.

For odd \(f\) the standard large Ree subgroup consists of the fixed points of \(F_2^m\tau\), by \cite[scan pp.~184--186]{St}. If \(w\) lies there, Lemma E.2 gives
\[
 \operatorname{tr}A(w)=\operatorname{tr}A(F_2^m\tau(w))
   =(\operatorname{tr}B(w))^{2^m}.
\]
The traces are conjugacy invariant, so the inequality excludes all conjugates as well.
\end{proof}

\subsection{The fields of order eight and sixty-four}

Use the moduli \(u^3+u+1\) and \(u^6+u+1\), respectively. In the order of \S\ref{sec:e-roots}, the decimal parameters are
\[
\begin{array}{c|rrrrrrrrrrr}
8&5&2&7&2&4&6&1&0&6&4&3\\
64&35&27&57&62&61&8&58&24&5&23&15 .
\end{array}
\]
Multiplication by the root rows gives \(X^2=Y^3=Z^7=I\) and
\[
 (\operatorname{rank}(X-I),\operatorname{rank}(Y-I),\operatorname{rank}(Z-I))
    =(12,18,22)
\]
in both fields. Starting with the identity, multiply on the right by \(Z\) or \(ZY\) at each digit. For each word matrix \(W\) below, repeated squaring gives \(W^a=I\) and \(W^{a/\ell}\ne I\) for every prime \(\ell\mid a\), where \(a\) is the indicated order. The last column is checked by the same modular powering test.
\begin{center}\small
\begin{tabular}{@{}rllrr@{}}
\toprule
\(q\)&Word&\(a\)&Prime \(r\)&\(\operatorname{ord}_r(2)\)\\
\midrule
8&\texttt{1001010111110000111}&\(4097=17\cdot241\)&241&24\\
8&\texttt{001011101011010110011}&\(4033=37\cdot109\)&109&36\\
64&\texttt{0001101}&\(16777217=97\cdot257\cdot673\)&97&48\\
64&\texttt{0110001}&\(16773121=433\cdot38737\)&433&72\\
\bottomrule
\end{tabular}
\end{center}
Both words in each field use the same pair. Since \(A\) is faithful, Lemma E.3 gives generation. Write \(t^0\) for the parameters over \(\mathbb F_8\).

\subsection{Absolute irreducibility from a rank-four projection}\label{sec:e-proj}

\noindent\textbf{Lemma E.5.}
In either of our two modules suppress the module subscript. Assume \(Z=XY\), \(Z^7=I\) and \(P=\sum_{j=0}^6 Z^j\) has rank four. Let \(R\) consist of four independent rows of \(P\) and \(L\) of four independent columns. Suppose that, as \(g\) ranges over words in the pair,
\begin{enumerate}
\item the rows of \(Rg\) span the full row space,
\item the columns of \(gL\) span the full column space, and
\item the matrices \(RgL\) span the full algebra of four by four matrices.
\end{enumerate}
Then the pair acts absolutely irreducibly on this module.
\begin{proof}
As seven equals one in characteristic two, \(P\) projects onto the fixed space of \(Z\). Write \(P=LMR\) for an invertible four by four matrix \(M\). The third condition shows that the span of \(PgP=LM(RgL)MR\) is \(L\operatorname{Mat}_4 R\). Multiply on the left and right by words and use the individual matrix units in the middle. This gives every outer product of a column of \(g_1L\) and a row of \(Rg_2\). The first two conditions now give the full matrix algebra. All these operations take place in the associative algebra of the group, and the spanning property persists after scalar extension.
\end{proof}

For the rank computations below, scan the rows and columns of \(P\) in order, retaining each original vector which increases rank. Starting with the resulting row and column spaces \(U_0,V_0\), iterate
\[
 U_{j+1}=U_j+U_jX+U_jY,\qquad V_{j+1}=V_j+XV_j+YV_j.
\]
Induction on length gives exactly the spans up to length \(j+1\), even if only independent vectors are retained at each step. For the third test enumerate the words in \(Z,ZY\) of each length from one to seven, flatten \(RgL\) in row order and accumulate their rank. This takes at most \(2^8-2\) small matrices.

\subsection{A curve satisfying the seventh-power relation}

Fix \(t_9=6,t_{10}=4\), leaving \(t_{11}\) free. This gives a nine-dimensional affine space over \(\mathbb F_8\) containing \(t^0\), with 6 and 4 in the encoding above. Write \(z(t)=x(t)y,\ z_0=z(t^0),\ Z_0=A(z_0)\). We work first over the algebraic closure.

\smallskip
\noindent\textbf{Lemma E.6.}
There is a geometrically irreducible curve \(C\) over \(\mathbb F_8\) in this space passing through \(t^0\), with \(z(t)^7=1\) everywhere on \(C\). We have
\[
 d=\deg C\le D=8^8=2^{24},\qquad \deg h\le4,\qquad \deg b\le88,
\]
where the latter degrees are in the ambient coordinates. The restriction of \(h\) to \(C\) is nonconstant, and \(h(t^0)=5,\ b(t^0)=0\).

\begin{proof}
\emph{The full relation.}
On both \(A\) and \(B\) the matrices of \S\ref{sec:e-roots} give rank 22 for \(z_0-I\). Invariants for a cyclic group of order seven are exact in characteristic two, so the fixed dimension on the adjoint module is eight. In the smooth group \(\mathbf G\) consider the closed subscheme \(E\) defined by \(g^7=1\). Up to translation the differential of the power map at \(z_0\) is
\[
 \sum_{j=0}^6\operatorname{Ad}(z_0)^j,
\]
a projection of rank eight. Thus \(\dim T_{z_0}E=44\). The conjugacy orbit through \(z_0\) lies in \(E\), and the orbit map has differential of rank
\(\operatorname{rank}(\operatorname{Ad}(z_0)-I)=44\).
Hence the dimension reaches the tangent bound, so \(E\) is smooth of codimension eight there. In a smooth ambient scheme it is locally cut out by eight equations. Pulling them back by \(t\mapsto z(t)\) and applying the height theorem in dimension nine gives local dimension at least one for the full relation. No injectivity of the differential of the representation of dimension 26 is needed.

\smallskip
\emph{Eight equations of low degree.}
On \(A\), write \(U_{r_i}(t_i)=I+t_iD_i+t_i^2E_i\). Start a list with \((I,0)\). At step \(i\) replace each \((T,j)\) by
\[
 (T,j),\quad (TD_i,j+1),\quad (TE_i,j+2).
\]
Discard zero matrices and retain repetitions. Each step introduces a fresh variable, so the choices give distinct monomials of the indicated total degrees. Using the root rows over the prime field gives final counts \(1,11,35\) in degrees \(0,1,2\) and none higher. Hence \(X,Z=XY,Z^{-1}=Y^2X\) have degree at most two. By Lemma E.2 a root element on the quotient has degree at most four, giving \(\deg X_B\le44\). This proves both trace bounds.

Consider
\[
 K(t)=(Z^3-Z^{-4})Z_0^4=(Z^7-I)Z^{-4}Z_0^4.
\]
The first expression has degree at most eight. The second vanishes on the full solution scheme and has the differential of \(Z^7-I\) at the base point. Number the entries in row order from zero and take
\[
 0,\ 2,\ 3,\ 4,\ 7,\ 8,\ 10,\ 11.
\]
The Jacobian determinant in the first eight parameters at \(t^0\) has code 6. To reproduce it use additivity and commutation of the root groups, which give \(\partial_i Z=D_iZ\). For each \(1\le i\le8\), start with \(T_0=I,J_0=0\) and compute
\[
 T_{j+1}=T_jZ_0,\qquad J_{j+1}=J_jZ_0+T_jD_iZ_0\quad(0\le j<7).
\]
The eight selected entries of \(J_7\) form the \(i\)-th column.

\smallskip
\emph{Equality of the germs.}
The intersection of these eight equations is smooth of dimension one at \(t^0\), with a one-dimensional regular local domain as local ring. The local ring of the full solution scheme is a quotient and still has dimension at least one by the first step. Every nonzero ideal would lower the dimension, so the kernel is zero. Thus the unique geometric component through the point satisfies the full relation on an open subset and hence everywhere. This is \(C\). The equations and the point are defined over \(\mathbb F_8\), so uniqueness gives descent under the eighth-power Frobenius. B\'ezout's inequality on the codimension-eight component gives \(d\le8^8\).

\smallskip
\emph{Variation of the trace.}
Extend the differential calculation to all eleven parameters. For
\(v=(4,6,0,0,2,0,2,0,0,0,1)\)
the corresponding linear combination of the eleven \(J_7\)'s vanishes. The ninth and tenth components are zero, so \(v\) spans the tangent line at \(t^0\). Using \(\partial_i h=\operatorname{tr}(((D_iZ)Z+Z(D_iZ))Y)\) gives
\[
\begin{aligned}
 h(t^0)&=5,\qquad b(t^0)=0,\\
 dh_{t^0}&=(7,4,0,4,0,1,0,0,0,0,0),\qquad dh_{t^0}(v)=4 .
\end{aligned}
\]
In particular \(h\) is nonconstant on the curve.
\end{proof}

\noindent\textbf{Lemma E.7.}
There is a polynomial \(\Delta\) of degree at most \(77088\), nonzero at \(t^0\), such that at each \(t\in C\) with \(\Delta(t)\ne0\) both actions are absolutely irreducible.
\begin{proof}
On each module the ranks of \(P\) and \(I-P\) are lower semicontinuous and sum to 26. Hence each is locally constant. By irreducibility of \(C\) and the base point calculation, \(P\) has rank four on all of \(C\). The procedure in \S\ref{sec:e-proj} at \(t^0\) gives the following table on each module.
\begin{center}\small
\begin{tabular}{@{}llll@{}}
\toprule
Vectors & Lengths & Cumulative ranks & Entry degree at most\\
\midrule
Rows of \(Rg\)&0--4&\(4,12,16,20,26\)&\(11\cdot44\)\\
Columns of \(gL\)&0--5&\(4,8,12,16,20,26\)&\(11\cdot44\)\\
Flattened \(RgL\)&1--7&\(2,3,5,7,11,14,16\)&\(19\cdot44\)\\
\bottomrule
\end{tabular}
\end{center}
For each module fix the four row and column indices chosen at \(t^0\) and the original vectors and words giving bases in these three tests. Keep the words whenever an independent original vector is retained. The three determinants formed from these vectors before elimination are nonzero at the base point. Each projection uses at most six occurrences of \(X\), and each letter at most one. Charging degree 44 per occurrence gives the last column. The product over the two modules satisfies
\[
 \deg\Delta\le2\cdot44(26\cdot11+26\cdot11+16\cdot19)=77088<2^{18}.
\]
Nonvanishing of the third determinant alone forces independence of the four rows and of the four columns, for otherwise all the \(RgL\) have a common nonzero left or right kernel. Hence Lemma E.5 applies on both modules.
\end{proof}

\subsection{Imposing all three conditions over the target field}

Let \(\widetilde C\) be the normalization of the projective closure of \(C\), a smooth projective geometrically irreducible curve over \(\mathbb F_8\). Its genus satisfies
\[
 2g\le(d-1)(d-2)\le2^{48}.
\]
Indeed, over the algebraic closure choose a general hyperplane cutting the projective curve transversely at \(d\) distinct smooth points. If \(H(j)\) is the dimension of degree \(j\) in its homogeneous coordinate ring, injectivity of multiplication by the hyperplane equation shows that \(H(j)-H(j-1)\) is at least the evaluation rank in degree \(j\) on the \(d\) points. Choose two linear forms whose ratio is defined and takes distinct values there. Their degree-\(j\) monomials give a Vandermonde matrix of rank \(\min(j+1,d)\). Summing from \(H(0)=1\) gives
\[
 H(a)\ge ad+1-(d-1)(d-2)/2
\]
for large \(a\). The sections remain independent on pullback to the normalization. Since a pulled-back hyperplane has degree \(d\), Riemann--Roch gives \(H(a)\le ad+1-g\), as required.

Assume \(3\mid f\), so that \(\mathbb F_8\subseteq\mathbb F_q\). Hasse--Weil (B.~Poonen, \emph{Rational Points on Varieties}, Cor.~7.2.1) gives
\[
 \#\widetilde C(\mathbb F_q)\ge q+1-2^{48}\sqrt q.
\]
A polynomial of degree \(e\) nonzero on the generic point gives, by homogenization and pullback, a section with zero divisor of degree \(ed\). This counts branches at singularities as well. We make the following deductions from the bound.
\begin{enumerate}
\item Infinity costs at most \(D\) points, and the six minors in Lemma E.7 at most \(2^{18}D\). Both modules are absolutely irreducible at every remaining point.
\item The union of the proper subfields has fewer than \(2\sqrt q\) elements, by summing \(2^i\) up to \(i=\lfloor f/2\rfloor\). By Lemma E.6 no \(h-c\) for such \(c\) is identically zero, so each fibre costs at most \(4D\). This excludes proper subfields at a cost of at most \(8D\sqrt q\).
\item If \(f=2m+1\), the function \(h-b^{2^m}\) has value 5 at \(t^0\) and degree at most \(88\sqrt q\). Excluding the large Ree subgroups thus costs at most \(88D\sqrt q\) further points. This step is unnecessary for even \(f\).
\end{enumerate}
At least
\[
 q+1-(2^{48}+96D)\sqrt q-(2^{18}+1)D
\]
points remain. For \(f\ge99\) we have \(\sqrt q>2^{49}\) and
\((2^{49}-2^{48}-96D)2^{49}>(2^{18}+1)D\).
Take the image of such a point on the affine curve. Its single tuple of parameters gives generation by Lemma E.4 and the seventh-power relation by Lemma E.6. If any of \(x,y,xy\) were the identity the group would be cyclic, so all three orders are exact.

\subsection{The thirty remaining fields}

For \(f=9,12,\ldots,96\), Table E.A gives \(f,a\) in decimal followed by the eleven parameters in hexadecimal. If \(a=\sum_i a_i2^i\), the field modulus is \(M(u)=u^f+\sum_i a_i u^i\). These tuples are checked independently and need not belong to the curve. The four tests on each row are as follows.
\begin{enumerate}
\item Square \(u\) repeatedly modulo \(M\). For \(1\le i\le\lfloor f/2\rfloor\) one gets \(\gcd(u^{2^i}-u,M)=1\). A reducible \(M\) would have an irreducible factor of some degree \(i\le f/2\) dividing \(u^{2^i}-u\).
\item Assemble both actions in the specified root order. On each, \(X,Y,XY\) are nonidentity with respective powers two, three and seven equal to the identity, and the seven-term sum has rank four.
\item Apply \S\ref{sec:e-proj} on each module. The row, column and compression ranks reach 26, 26 and 16 by lengths four, five and seven.
\item Take the two traces of 01. Find the first positive return time of the first under squaring. When \(f\) is odd square the second \((f-1)/2\) times and compare with the first.
\end{enumerate}
For example, \(f=9\) gives modulus \(u^9+u+1\). The two squaring sequences in decimal are
\[
\begin{aligned}
 477&\to169\to39\to19\to261\to401\to225\to127\to331\to477,\\
 251&\to315\to195\to125\to335 .
\end{aligned}
\]
The first trace generates the field, and \(335\ne477\) excludes the Ree case. The first column below ranges over \(9+3j\), \(0\le j<30\). In all thirty cases both actions pass the rank and relation tests, and the first trace has return time \(f\). All fifteen odd exponents give the required inequality. Applying Lemmas E.5 and E.4 and combining with the order and curve arguments proves Proposition E.1.\hfill\(\square\)

\smallskip
\noindent\textbf{Table E.A.} Each record occupies four lines. The parameters after \(f,a\) are grouped in successive batches of \(3,3,3,2\).
\begingroup
\scriptsize
\begin{verbatim}
9 3      15c f2 3a
         6a 1b6 c
         16 1a2 4
         fc 1d3
12 9     8ce 35 152
         3b0 396 5ed
         cc 989 3
         4a2 983
15 3     bfc 453c 41f1
         6bb 167c 7af9
         41a6 5317 2
         1632 154f
18 9     3ad0 15725 2212a
         3f974 3ea11 335ca
         c2b0 2527c 2
         248 1200
21 5     1dd917 6524a 6d08
         6f751 126644 7b7d0
         221fe c2b35 2
         9c435 13e1a5
24 27    41e5e4 74d9f4 4b1db0
         671d13 966da0 5d9d2c
         bf8d83 65dc98 2
         4434c e2ad
27 39    2f330a8 272167 243b071
         680d7fb 2d88fab 583a19b
         5e6590d 5c8131c 5
         3534933 438bb57
30 3     1883b85e 3b774a80 78d3e09
         3125abb0 137f4200 36f4ce8c
         36cc6aa 3daebd6f 2
         1cfcaa79 177b40fa
33 75    174999b18 11875bb2b 1ee17fbb9
         f8369239 edd071d8 1be4db33b
         10528bcf4 1e30624a6 3
         11c63be39 1f78d71c9
36 53    b758583fe 5d0c1b4a0 93afec894
         c537d97c4 80ef86728 cd911099a
         28183410c 910e696e8 7
         973b4a9d6 e5ceb33af
39 17    f631b1a53 3b2da17ff2 3349d098c8
         6410b9415a 306d48fafc 40f5698ff7
         32b1926d9 1256b2af4e 2
         77312534b2 6ebe9f536a
42 39    3a4afe486be 25a9db1424f 126898dbcd0
         259fe44b9c2 31c110afb5a 190d943a79c
         1cf29e54fc3 27df58c6064 2
         3be67b8204f 262680381dd
45 27    1809b7516f08 4b31411a4ca 1e432feec97f
         d73e4e49f04 1c015783e135 191773477e75
         125882f0f21d 1f222916ccb3 2
         87fe125e44c 1a60b53514de
48 45    fe9681f383 add723a3a948 4ad6837822c9
         ad12d15e1015 5c0cc70ed0f9 d5fadcde7e46
         136184833e28 473da68d7f7d 2
         68ec5c7e0d29 12f171bdfda3
51 75    792f7c2416f96 73cf435f14c7d 5d9356c6cfe81
         56f123c28133a 211d2282509a1 65b069587a5a7
         78851704936e1 4b1cbcf21d342 5
         25e160d5f55b8 652c8959d931b
54 125   5e5290d48bab6 1e896683e40241 b8aaa3902eb8a
         e69e049cd160 5bd2170e61c79 3772448f626a74
         75e2ece1ed241 14ebe1200d0cd9 3
         21e728a18acdc9 3136e59276e212
57 17    530edcdcc5882b 780d957988f3b8 d07fe7a0c2a3ec
         187a2b0998e62c0 ded36d4246a51a 96297e76c6aa13
         128170b47a782e6 1e553825db45b21 2
         662fe54b241739 8981d5ca3b9271
60 3     d8192e3f4b256b1 44687c7c1e02356 4f808bc3d8e6ee6
         1440c5b123a12b b8a5fa0e0402c1d 473d5ecfa3fd4da
         4e1cb7c50b58f5 992bc99d1d5e8b1 3
         4bfa1b568b20f79 3f31b4da8dbe90a
63 3     6931e1a89bf87a6c 383e0f181cabd320 5cfd09db35c49f63
         45ed130449c1e68c 3123ee5edd34b8b4 6f3ce02b7f0ca452
         399b03cd0af5804e bc8df69b98bc5b 2
         114053d165d00e4 6120c163b4b13
66 9     1c2f80b603607f37 1e3e10a44a74c961b 1e300333abc88c5e
         36e6f904ed58ea614 d8e7d4a952f2d5d4 c2af878d56b0e840
         31dabc13af79f3325 31b0d3ecf95891658 2
         4141a0020c02934 30486426582c25
69 101   12ad77f3c56fc0afd9 1f780815c48213d82b 1ccd902008bc674d23
         d1735bed748ec57aa 12b655d76838e4d278 19873695418ce44063
         11afca496dc769e7bc 1cfa9aa47c604b56ba 2
         1e6feda422a4d9a937 6352a09b88e0a24a5
72 95    a1cc389839ee63fb59 15e4420865f99674de b3b107b4312fa9c1b7
         e7718a75327300b4cf a85d362a9bdcf82b91 6b1143b545f98ac6c0
         a3f7d45fb53eab4c0b 4910253c99c503709b 2
         55bd50b8031cd070e8 fa05f183ac1f24e58a
75 75    10f4845b4abd7fb9f62 10384342aef867f89e1 6cc78fa1d2061fff9
         1f5d5def75db87eadc0 facc97053755eaeb47 6edba09f6f3972a4952
         6e4352747f809859125 5f16f4e1047cace67d0 2
         4a12eb3d672f236dba5 5d8f2f0ba926d544885
78 95    20841b3134b5a3eb3841 12ff4bd3e2ef29a2cd87 1c43810240e230faaa17
         1784d20b3ca1da48c183 1ac4522a6c398da6936d 27f7f60ba8ef157755cc
         3a6307f4b043a6f1c07b 6d105b1a73593e60c39 2
         2b86914e6de75c01392d 14409270108dd46240ac
81 17    14febdac498f0b30fd099 1604309b55adf039f5fac 6b5d3c1afb4c02d72e05
         19c0c3a96bff804460e01 1b9626f586c4c1cd9c1f6 16e0d1312d440640bc4fa
         80cd2c5eb11589a28bd3 af7054d81a493f6b6ead 2
         f6e9c3f8e531e29d254 1ce9b5e3a03a672d61cf
84 33    b1f4179f3251e745e0ed9 5c943ef5bd2cb3a83118e ba01c06ff852b6a1543f8
         445b5d1d272969187d2eb 6dee28e2413c42a4a37e9 ec73228e153ab8a5987f
         bb35ceff9e34b982c6817 a6d3f421305d5441242aa 3
         3384d91d68c044a7310ec 96289a0350f13fc4a8018
87 163   d2c7dda707a536072ca49 479f9bf6b0d1d4562f1f6e 39aa550daf65defc22ce7c
         64e96fdcd3260e24caeeea 1cdb19c7b0075f19718bd0 19eea0f6f62fb46c5f0c07
         2ebb24b0322596dfdb5f9c 4548e7033e06a99c96a53c 2
         65b5b15a5b9a39959267b8 4cc33b6895884f0cf4b919
90 45    34a5f42b5a4febe21145527 c18b440a3d8b3fa1d63dba 31d653d981b4efcc7ceaf02
         216ee40e7e1aa2a3189ce71 1435be9e86aacb044d7ec30 18d301c81ad8861de37d0dd
         e184efb02f4a072b75fe6a 144e64d4fd9e59f8b2b4a6 2
         10dfa9e6e964f3451a60d0f 21a928ec04e02bb1a2cd4b5
93 5     13641baff8957bba8c11e441 5a05b37798ee0d66fb4f255 18ac75ff27f9ad45eb4fcd5d
         58a3df403978d2cfca75df1 1d2ed8b14e80869fd4ff818a 98e1c079ca5ffe578c15015
         de4a3d4fe744e06de4469e2 acfd538005d1d3b63e37e31 2
         8d2204659cedb2c6df270a9 139f8cb6ed9d0c0adad2bcc3
96 111   48e376834855fc1c61c3eaae 13561243d0e144258cb5dc27 b17db99af2d48457efc03307
         e3f1b4737f691084fe513d3f 105bb0a8e7567a21042980bf 9de3540c08a634022cd4fcb7
         7fb7d3ba25c153c336da90de d2233d5c3701ab32639989f2 2
         10c78a5972fd5d6058f2333f 6e8ba961b9c78ccc7f57c834
\end{verbatim}
\endgroup

\section{A six-dimensional construction over the ground field}\label{sec:f}
We first construct a fixed element of order three. In a basis determined by a
ternary form, a whole family of involutions can then be written down without
changing this element. The signs on the three summands matter, in particular
if the construction is used before folding the root system.

\subsection{An integral model and the order-three element}
Take the simply laced Cartan matrix \(C\) on the chain \(0,1,2,3,4\)
with one additional vertex \(5\) joined to \(2\). Start a queue with
\(v=(1,0,0,0,0,0)\). For each entry in order and for \(j=0,\ldots,5\),
if \(v_j=1\), append \(v-C_{j,*}\) unless already present. This gives
27 labels. The matrix \(e_j\) has a one in position \((v,v-C_{j,*})\)
for each such step and zeros elsewhere. Put
\[
 A_0=e_5,\quad A_1=e_2,\quad A_2=e_1+e_3,\quad A_3=e_0+e_4,\qquad
 D=\begin{pmatrix}2&-1&0&0\\-1&2&-2&0\\0&-1&2&-1\\0&0&-1&2\end{pmatrix}.
\]
Here \(D\) has the roots indexing its rows and the coroots its columns.

\noindent\textbf{Root Lemma.}
The simple root groups and their Weyl representatives in a faithful
representation of the split group over a finite field are given by
\[
 u(A,t)=I+tA+t^2(A^2/2),\qquad
 n(A)=u(A,1)u(A^\top,-1)u(A,1)
\]
for \(A=A_j\), with \(A_j^\top\) giving the opposite groups. The division
by two in the divided power is made over the integers.

\begin{proof}
Set \(H_j=[A_j,A_j^\top]\). The \(H_j\) are integral diagonal matrices
and \([H_j,A_i]=D_{ij}A_i\). For \(i\ne j\) the two checks are
\([A_i,A_j^\top]=0\) and \((\operatorname{ad}A_j)^{1-D_{ij}}A_i=0\).
For clarity, to reproduce the second check put \(m=1-D_{ij}\). Starting
in each row, follow \(A_j^{m-h}A_iA_j^h\) in row order for \(0\le h\le m\),
branching at each sum of two elementary operators. Add
\((-1)^h\binom mh\) at every endpoint, with multiplicity. The resulting
27 entries vanish for each row of the twelve ordered pairs. Transposition
gives the negative relations. The simple operators have cube zero and
their squares are even integral matrices. All the simple divided powers
and the Cartan binomial coefficients thus preserve the lattice.
The integral Chevalley construction \cite[pp.~23, 26--27]{St} now gives
all root groups by Weyl conjugation. There is an entry with nonzero
linear coefficient one and zero quadratic coefficient, so the action of
the finite simple group is nontrivial and hence faithful. Reading the
joint diagonal entries of the \(H_j\) gives the 24 short weights once
each and the zero weight three times.
\end{proof}

To fix all signs, start with the four simple roots in order. For a root
\(r\) and its matrix \(M\), append the four successors in order,
processing only the first occurrence of a root:
\[
 (r,M)\longmapsto
 (r-(rD_{*,j})\varepsilon_j,\ n(A_j)M n(A_j)^\top).
\]
Here \(\varepsilon_j\) denotes a coordinate row. Order the positive roots
by height and then lexicographically in their four coordinates. Denote
their matrices by \(E_0,\ldots,E_{23}\) and set \(E_{j+24}=E_j^\top\).
From now on in this section the characteristic is odd. Put
\[
 a=n(A_0)^2,\quad b=n(A_1)^2,\quad
 T(A)=u(A,1/2)n(A)u(A,1/2),\qquad Y_0=T(E_1)T(E_3).
\]
Multiplication gives \(Y_0^3=I\) and \(bY_0b=Y_0^{-1}\).

\subsection{Coordinates attached to a ternary form}
Let \(H\) be a nonsingular symmetric matrix of size three over \(k\).
Use the alternating form \(B_H\) and the two spaces
\[
 B_H=\begin{pmatrix}0&H\\-H&0\end{pmatrix},\quad
 V=k^3\oplus k^3,\qquad
 \mathcal V=V\oplus V\oplus\bigwedge\nolimits^2 V .
\]
On the first two copies write four consecutive columns
\(x_1,x_2,x_3,x_4\) of size three. Write the last summand as \((u,A,v)\).
The two exterior squares of triples use coordinates in order \(12,-02,01\)
and the mixed term \(A_{ij}\) is the coefficient of \(e_i\wedge e_{3+j}\)
with indices starting at zero. Thus in passing from a lexicographic
exterior-square basis one changes the sign of the middle coordinate of
each triple. Define
\[
 \delta(A)=(A_{12}-A_{21},A_{20}-A_{02},A_{01}-A_{10})^\top,\quad
 K(w)=\begin{pmatrix}0&w_2&-w_1\\-w_2&0&w_0\\w_1&-w_0&0\end{pmatrix}.
\]
Define \(Y(H)\) on columns by
\begin{equation}\label{ycoord}
\begin{aligned}
 x'_1&=(x_1+3x_4)/4-H^{-1}\delta(A)/2,&
 x'_4&=(3x_1+x_4)/4+H^{-1}\delta(A)/2,\\
 x'_2&=-x_2/2-H^{-1}v,&x'_3&=-x_3/2+H^{-1}u,\\
 u'&=-u/2-3Hx_3/4,&v'&=-v/2+3Hx_2/4,\\
 A'&=(A+3A^\top)/4+3K(H(x_1-x_4))/8 .
\end{aligned}
\end{equation}
The first generator will be
\begin{equation}\label{xcoord}
 X(M)=\diag(-M,M,-\textstyle\bigwedge^2 M).
\end{equation}

\noindent\textbf{Lemma F (simultaneous realization).}
Suppose \(k\) has characteristic zero or at least five. Write \(J_j\)
for the anti-identity of size \(j\), and \(H_0=8J_3/9\).
Suppose that \(P^\top H_0P=cH\) for some \(P\in\GL_3(k)\) and \(c\in k^\times\).
If
\[
 M^2=I,\qquad M^\top B_H M=-B_H ,
\]
then \(X(M),Y(H)\) lie in a single copy of the split \(F_4(k)\), and
have orders two and three, respectively. This copy can be chosen using
only \(H,P,c\). The similarity condition always holds over a finite field
of characteristic at least five. The order of the product requires a
separate calculation.

\begin{proof}
List the six nonzero entries of \(E_2\) in increasing row order. Use their
row indices, then their corresponding column indices, then the positive
positions of \(b\) in increasing order. In this order \(b=\diag(-I,-I,I)\).
Apart from \(E_2,E_{26}\), the root matrices commuting with \(b\) are
indexed by
\[
 0,8,9,10,11,13,19,20,23,24,32,33,34,35,37,43,44,47.
\]
Put \(B=\diag(1,-1,1,-1,1,-1)J_6\).
Each of the eighteen root groups acts by the same \(r(t)\) on the two
six-spaces. For the nine positive roots the linear terms are square-zero
matrices, three with one entry and six with two, all entries being signs.
Together with their transposes they cover exactly the thirty off-diagonal
positions. The equations \(r(t)^\top B r(t)=B\) identify them as all
the elementary symplectic root groups. Write the last block as \(z(t)\).
We need a unimodular change \(T_0\) with
\[
 z(t)T_0=T_0\bigwedge\nolimits^2 r(t).
\]
Here are finite instructions for obtaining it. At \(t=1\) stack the eighteen
linear systems, with unknowns in row order. The nullity is two. In reduced
row echelon form, order the free variables by increasing column and use
the two coordinate vectors as their values. Of the combinations of the
resulting solutions with coefficients \(1,l\), for \(l=0,1,-1,2\), take the
first invertible one. Its determinant is \(-1\). Test the displayed
identity and the symplectic identity at \(t=0,1,2,3,4\). Both have degree
at most four, giving integral identities before reduction.

Let \(M_0\) be diagonal with the entries of \(a\) in the first group of
six positions. Comparing the signs on each column of \(T_0\) shows that
in this basis
\[
 a=\diag(M_0,-M_0,-\textstyle\bigwedge^2 M_0),\qquad
 M_0^\top BM_0=-B.
\]
In particular \(ab=X(M_0)\). This product accounts for the minus sign
on the first block of \eqref{xcoord}. For comparison, the entries of
\(M_0\) are \(1,-1,-1,1,1,-1\) in order. Starting instead from \(a\)
amounts to using \(-M_0\) in \eqref{xcoord}.

Indexing from one, let \(R\) have entries \(9/8\) at
\((1,4)\), \((3,5)\), \((5,6)\) and \(3/2\) at \((2,1)\), \((4,2)\), \((6,3)\), all others
zero. Then
\[
 \det R=19683/4096,\qquad R^\top BR=-\tfrac{27}{16} B_{J_3}.
\]
Conjugating the original ordered matrices by the basis matrix
\(\diag(R,R,T_0\bigwedge^2 R)\), with its inverse on the left, gives
\eqref{ycoord} for \(H_0\) by comparing the 27 rows. It fixes \(b\) and
replaces \(M_0\) by \(R^{-1}M_0R\). Both eigenspaces of any anti-symplectic
involution are totally isotropic and their dimensions sum to six. Thus
they are complementary Lagrangians. Choosing dual bases shows that the
symplectic group acts transitively on these ordered decompositions over
\(k\). Conjugation of \(ab\) by \(\diag(S,S,\bigwedge^2 S)\), using the
symplectic root groups above, therefore supplies every such first element
for \(H_0\). This changes the first element alone. No centralizing
condition on \(S\) relative to \(Y(H_0)\) is required.

Finally take \(D_1=\diag(P,P)\) on each six-space and
\((c/\det P)\bigwedge^2 D_1\) on the last block. On the exterior square
of a triple the matrix is \(\det(P)P^{-\top}\) in covector coordinates.
The scalar corrects the two directions of the off-diagonal maps. For
instance the coefficient from \(v\) to \(x_2\) becomes
\(-cP^{-1}H_0^{-1}P^{-\top}=-H^{-1}\), and the reverse transformation
uses \(c^{-1}P^\top H_0P=H\). For the mixed block use
\(P K(w)P^\top=\det(P)K(P^{-\top}w)\). This proves \eqref{ycoord} in
the new basis, transporting the anti-symplectic condition and exterior
square with it. Over a finite field of odd order, a scalar can first
match the discriminants in odd dimension. Classification of nonsingular
symmetric forms then gives \(P\).
\end{proof}

\subsection{What passes to the two forms of type \texorpdfstring{\(E_6\)}{E6}}
\noindent\textbf{Corollary to Lemma F.}
Under the same characteristic assumption, the integral root elements
above and \(a,b,Y_0\) are defined over the ground field before folding.
To use \(H=I_3\) over \(k\), assume that \(P^\top H_0P=cI_3\) with
\(P\in\GL_3(k)\) and \(c\in k^\times\). This holds over the finite
fields in Lemma~F. For a general field we may instead make the change
over an extension realizing that similarity. The integral identities
preceding the change are independent of this hypothesis.
Put \(H=I_3,\ J=B_{I_3}\). Suppose in the same basis the six-dimensional
factor \(\SL_6\) acts by
\[
 \iota(A)=\diag(A,A,\textstyle\bigwedge^2(J^{-1}A^{-\top}J))
\]
and the initial involution has its last block in this identification.
Then for an involution \(M\) with two three-dimensional eigenspaces
the corresponding pair has the form
\[
 X_E(M)=\diag(-M,M,-\textstyle\bigwedge^2(J^{-1}M^\top J)),
 \qquad Y=Y(I_3).
\]
On the anti-symplectic orbit \(J^{-1}M^\top J=-M\), which gives
\eqref{xcoord}. For a graph automorphism acting on the six-dimensional
factor by a conjugate of inverse transpose one still needs the image of
the involution coset representative to determine the sign.

\begin{proof}
The two sums of simple operators fold pairs of nonadjacent nodes, so
the corresponding root elements are products of two commuting root
elements. The other two are single root elements. Thus the root order
and \(Y_0\) remain valid. Two involutions of the indicated multiplicities
are similar over the ground field, and a diagonal element of the
centralizer adjusts the conjugating determinant to one. Conjugating
inside the indicated factor and using the change of ternary form in
Lemma~F gives the formulas.

The full intertwining condition can be tested as follows. Starting
with the six \(e_j\), repeatedly conjugate by \(n(e_j)\) and remove
duplicates by entrywise absolute value. Among the 72 roots, take the
thirty which commute with \(b\) and have nonzero first block. Write \(r\)
for the signed matrix unit on this block and \(v\) for the linear term on
the last. With the first ordering in the proof of Lemma~F, solve
\[
 (I+v)T=T\bigwedge\nolimits^2\!\big(B^{-1}(I-r^\top)B\big).
\]
The joint coefficient matrix has rank 224. Set the sole free variable
in row order to the sign giving \eqref{ycoord} for \(Y_0\) after the
change by \(R\). The integral solution has determinant \(-1\). The
quadratic term of the exterior square vanishes since \(r\) has rank one,
so these are identities for the full root groups. For the first element
compare the last block of \(a\) times \(T\) with
\(-T\bigwedge^2(B^{-1}M_0^\top B)\), and then multiply by \(b\).
Using only the eighteen symplectic roots leaves a two-dimensional space
of intertwiners and does not decide this extension.
\end{proof}

For the twisted form one must also check the graph action in the
chosen basis and simultaneous descent of both generators. The corollary
alone supplies neither the product relation nor generation in type \(E_6\).

\section{Rational classes and a pair over the field of eleven elements}
Suppose \(p\ne7\). On the seven-torsion in a split maximal torus take
exponents of the four simple-root values relative to a primitive seventh
root. In the order long, long, short, short a column \(v\) of exponents
transforms under reflection by \(v\mapsto v-v_jD_{*,j}\). Split Frobenius
acts by multiplication by \(q\). Semisimple centralizers in a simply
connected group are connected. Hence Lang--Steinberg gives a single
rational class in each stable geometric class.

Count fixed spaces on the module of dimension 26 and the adjoint module
by using respectively the short roots with two zeros, and all the roots
with four zeros. For the power classes relevant in \cite[Tables 1, 2 and
Corollary 10]{Pi} the calculation in \(\F_7^4\) gives
\[
\begin{array}{ccccc}
\text{class}&\text{dimensions}&\text{representatives}&
 \text{orbit size}&\text{stabilizing scalars}\\
\hline
7L &(4,12)&0010,\ 0012,\ 0020&96&1,6\\
7N &(2,10)&0011&192&\F_7^\times\\
7O &(4,8)&0101,\ 0111,\ 0123&288&1,6 .
\end{array}
\]
To reproduce this calculation start at the first unmarked column in
lexicographic order. Append its images under the four reflections, again
processing only the first occurrence of each column. Mark the orbit and
repeat. Each root with zero dot product contributes one fixed dimension.
Test the six multipliers on each representative for membership in its
own orbit. In particular the congruence restriction before Table 2 of
\cite{Pi} should not be read as imposing \(q\equiv\pm1\pmod7\) on \(7N\),
which is listed separately there. In characteristic three the 26 refers to
the Weyl module, and one uses \cite[Lemma 8]{Pi} for admissibility. At
\(q=11\) only \(7N\) is admissible.

\medskip
\noindent\textbf{Proposition 3.} \emph{The group \(F_4(11)\) is a Hurwitz group.}

\begin{proof}
Take \(X=ab\) in the Root Lemma coordinates. Starting at \(Y_0\), replace
\(Y\) by \(u(E_j,t)Y u(E_j,-t)\) from left to right in the following array.
\begin{center}\small
\begin{tabular}{@{}c*{21}{r}@{}}
\(j\)&37&10&47&8&34&23&26&13&33&11&35&32&9&2&26&23&34&8&47&10&37\\
\(t\)&0&10&1&2&9&0&4&0&4&7&9&6&6&6&0&3&5&6&10&9&9
\end{tabular}
\end{center}
Multiplication gives \(X^2=Y^3=(XY)^7=I\), with traces of \(X,Y,XY\)
equal to \(3,0,10\), respectively. All differ from \(27\bmod 11\).
Read \(0,1\) as \(XY,XY^2\) and multiply in written order. For each word
\(W\), with \(N=11^d-1\), one obtains \(W^N=I\) and the following entries.
\[
\begin{array}{crrrr}
 W&d&r&(W^{N/r}-I)_{00}& |W|\\\hline
 0011&12&1117&5&14521\\
 001001011&8&7321&2&14642
\end{array}
\]
The nonzero entry proves divisibility of the order by the prime \(r\).
For the last column divide the exponent by each prime factor as often
as the power remains the identity. The orders of 11 modulo the two primes
are 12 and 8. In the Table Lemma of Section~6, the parabolic and usual
positive-dimensional cases only require prime-to-11 factors from
\(11^i-1\) with \(i\le8\), so miss 1117. For \({}^3D_4(11)\) the extra
factor \(11^8+11^4+1\) divides \(11^{12}-1\). Together with the factors
for \(i=2,6\) and an outer factor of three this misses 7321. None of the
local or exceptional finite cases contains both primes. The isolated
\(A_1\) and \(G_2\) cases are absent in this characteristic and the field
is prime. This proves generation.
\end{proof}

\section{A double cover for the relation of order seven}
We vary the two complementary Lagrangians of the first element together
with the ternary form of the second. The resulting family also gives
the characteristic-zero matrices used in Section~8.

\medskip
\noindent\textbf{Curve Lemma.}
In characteristic zero or at least five put
\[
\begin{aligned}
 g(t)&=729t^6-2430t^5+3159t^4-2160t^3+999t^2-330t+41,\\
 h(t)&=729t^6-3888t^5+7047t^4-3996t^3-2205t^2+3516t-1187 .
\end{aligned}
\]
Take \(s^2=128g(t)\), excluding zeros of \((t-1)(3t+1)g(t)h(t)\), and
put \(d=s/(81(t-1))\). Form the matrices \(M,H\) of sizes six and three
from Appendix~\ref{coefs}, evaluating the fractions over their common
denominators. Then \(H\) is symmetric and
\[
 \det H=\frac{2h^2}{6561(t-1)^2g},\qquad M^2=I,\qquad M^\top B_H+B_HM=0.
\]
For \(X=X(M)\) and \(Y=Y(H)\) one has
\[
 (XY)^7=I,\qquad W=XYXY^2,\qquad
 \tr_{27}W=9t^2+3+\frac{4}{3(t-1)} .
\]
In characteristic zero each of the first six positive powers of \(XY\)
has trace \(-1\), and \(XY\) has characteristic polynomial
\((T-1)^3\Phi_7(T)^4\). The matrix identities hold before any similarity
test on \(H\). Ground-field membership uses Lemma~F.

\begin{proof}
Keep both coefficients in the basis \(1,s\) of the quadratic algebra.
Give \(t,s\) weights one and three. Reducing \(s^2\) does not increase
weight. Put
\[
 m=5184\cdot81(t-1)^3(3t+1)hg,\qquad n=8\cdot648(t-1)hg .
\]
For clarity, here is an interpolation certificate. For each triple
representing \((u+vd)/w\), divide \(mu\) by \(w\) and \(mv\) by
\(81(t-1)w\). Both remainders vanish, with integral quotients of degrees
at most 19 and 16. Use the three-by-three determinant expansion for
\(H\) and its adjugate for the inverse. This gives the determinant above
and weight bounds 19 for \(mM\) and 15 for \(nH,nH^{-1}\), clearing
constant denominators. The bounds for \(m^2 X,nY\) are therefore 38
and 15. Multiply pairs by
\[
 (a,b)(c,e)=(ac+128g\,be,ae+bc).
\]
For the seventh power and the trace after clearing denominators the
weight needed is at most \(7(38+15)=371\). At each integer
\(t=2,\ldots,374\) compute the two sides of the identities using this
product. Both components of each difference are zero. These are integer
comparisons in a free module of rank two even if a square root exists in
the specialized field. Interpolation gives integral identities which can
be reduced away from the excluded locus.

In characteristic zero \(g\) is square-free, so the curve is geometrically
irreducible. Each power trace has finite image by the seventh-power
relation and hence is constant. At \(t=2\) the six traces are all \(-1\).
Fourier inversion on the seventh roots gives the stated multiplicities.
\end{proof}

\section{Recognizing the image by a compression of rank two}\label{sec:identification}

\subsection{Proper subgroups in odd characteristic}

\noindent\textbf{Table Lemma.}
Let a nontrivial quotient of the \((2,3,7)\) triangle group be a proper
subgroup of the split group \(F_4(q)\), with \(q\) odd. The following
list of overgroups suffices. In an extension by a soluble group we may
pass to the kernel. We retain entries even when a congruence condition
might remove them.

\begin{center}\small
\begin{tabular}{@{}p{.245\linewidth}p{.68\linewidth}@{}}
\toprule
Source & Possibilities to consider\\
\midrule
Algebraic subgroups &
The four parabolic types, and \(B_4,D_4,A_1C_3,A_2\widetilde A_2,A_1G_2\),
including the relevant twisted forms and normalizers\\
Special embeddings & A single adjoint \(A_1\) in characteristic at least
thirteen, or a single \(G_2\) in characteristic seven\\
Field of definition & Proper subfield subgroups\\
Order prime to seven & The \(3\)-local case and the projective linear groups
of degree two with field sizes 17 and 25\\
Other finite cases & \({}^3D_4(2),\ \mathrm{PSL}_2(8),\
\mathrm{PSL}_2(13),\ \mathrm{PSL}_2(27)\)\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}
Use the entries for the simple group itself in
\cite[Theorem 1.1 and Tables 1, 7]{Cr}, and
\cite[Table 5.1]{LSS} for the maximal-rank connected subgroups and
their normalizers. The image is perfect, so its map to a soluble
quotient is trivial. In the last row, each element order divides
some member of
\[
  \mathcal M=\{8,12,13,18,21,28\}.
\]
Indeed the class orders in the ordinary table for \({}^3D_4(2)\)
in \cite{CT}, and the unipotent orders and split and nonsplit torus
orders in the three linear groups, give the following sets.
\begin{center}
\begin{tabular}{@{}ll@{}}\toprule
Group & Element orders\\\midrule
\({}^3D_4(2)\) & \(1,2,3,4,6,7,8,9,12,13,14,18,21,28\)\\
\(\mathrm{PSL}_2(8)\) & \(1,2,3,7,9\)\\
\(\mathrm{PSL}_2(13)\) & \(1,2,3,6,7,13\)\\
\(\mathrm{PSL}_2(27)\) & \(1,2,3,7,13,14\)\\\bottomrule
\end{tabular}
\end{center}
\end{proof}

\subsection{A matrix in the algebra and a word in the group}

\noindent\textbf{Proposition 4.}
Let \(p\ge5\). Use a single \(\mathbb F_q\)-point of the Curve Lemma
and its pair from Lemma F. Put
\[
  Z=XY,\qquad W=XYXY^2,\qquad
  P=\sum_{j=0}^6 Z^j,\qquad B=(X-I)P(X-I).
\]
Then \(X,Y\) generate \(F_4(q)\) if the following conditions hold.
\begin{enumerate}
\item The rank of \(B\) is two. Let \(U\) consist of two independent
rows of \(B\), and let \(C\) consist of two independent columns.
As \(u\) runs over words in \(X,Y\), the rows of \(Uu\) span a space
of dimension 26 and the matrices \(UuC\) span \(\operatorname{Mat}_2(\mathbb F_q)\).
\item The trace of \(W\) generates \(\mathbb F_q\) over the prime field,
and \(W^m\ne I\) for every \(m\in\mathcal M\).
\item If \(p=7\), then \(\deg\gcd(\chi_W,\chi_{W^2})=3\), where \(\chi\)
denotes the characteristic polynomial on the 27-dimensional module.
\end{enumerate}

\begin{proof}
In the integral basis of \S3.1, take the column \(v\) with entries
\(-1,1,1\) in positions \(12,13,14\) (numbered from zero) and zeros
elsewhere. For every \(i\) one has \(A_i v=A_i^\top v=0\).
Thus \(v\) and \(v^\top\) give fixed lines in the module and its dual,
with pairing three. The module is the direct sum of the trivial line
and the self-dual minimal module of dimension 26, as in \cite[\S2]{Pi}.
By the Curve Lemma, \(P\) has rank three in characteristic zero.
The factors \(X-I\) kill the trivial summand. Thus \(B\) has rank
at most two, and its minors of order three vanish identically after
denominators are cleared. This argument survives reduction at seven
since we never divide by seven.

On the minimal module the invariant form gives
\(X^*=X,\ Z^*=Z^{-1}\), hence \(P^*=P\) and \(B^*=B\).
The inverse of a word is again a word. By adjunction the spanning
condition for the rows therefore gives the corresponding condition
for columns. Write \(B=CQU\) with \(Q\) invertible. As \(u\) varies,
\(BuB\) spans \(C\operatorname{Mat}_2(\mathbb F_q)U\). Multiplying on
the left and right by words now gives the full matrix algebra on
the minimal module. In particular the action is absolutely irreducible.
The matrix \(B\) used here lies in the associative algebra. For tests
on orders and fields we use the actual group element \(W\).

We apply the Table Lemma, passing to the algebraic closure for the
algebraic subgroups. A proper parabolic preserves the top weight
space for its defining cocharacter, a nonzero proper subspace since
the short roots span the root lattice. The root lattices of the four
full-rank subsystems \(B_4,D_4,A_1C_3,A_2\widetilde A_2\) have indices
\(2,4,2,3\), respectively, by the square roots of the ratios of Gram
determinants. Each index is prime to \(p\). There is a nonidentity
point of the torus centralizing the subsystem. Its action on the faithful
minimal module cannot be scalar, since the ambient group is centreless.
This contradicts absolute irreducibility and also excludes the nonsplit
rational forms.

In the product \(A_1G_2\) irreducibility forces two nontrivial factors
of dimensions two and thirteen. Neither \(G_2\) nor the adjoint
\(A_1\) has a two-dimensional module with nontrivial action.
For a single adjoint \(A_1\), pull back to the simply connected cover.
By the tensor product theorem \cite{ST}, dimension 26 would require
one restricted factor of dimension 26 or two of dimensions two
and thirteen, up to Frobenius twists. In both cases the central
negative identity acts by \(-1\), so the representation does not
factor through the adjoint group. The trace condition excludes
subfield groups, since the original model is defined over the prime
field. The image has an element of order seven. Together with the
six power tests this excludes every finite exception in the list.

In characteristic seven we must also exclude a single \(G_2\).
The restriction to the algebraic subgroup would still be irreducible,
since any submodule is invariant under the finite subgroup in question.
Each nontrivial tensor factor has dimension at least six by its
Weyl orbit, so only one restricted highest weight and its twists
need be considered. Here is a short weight calculation for this case.

For each of the 49 weights \((a,b)\), \(0\le a,b<7\), start with
\((a,b)\) and close under the reflections
\[
 (i,j)\longmapsto(-i,j+i),\qquad (i,j)\longmapsto(i+3j,-j).
\]
At a weight \((i,j)\) already obtained, test the two upward steps
\((i+2,j-1)\), \((i-3,j+2)\). If some Weyl image \((x,y)\) of an
upward step has
\[
 2(a-x)+3(b-y)<0\quad\text{or}\quad a-x+2(b-y)<0,
\]
the step lies outside the weight set, since all weights are below
the highest weight in the positive root order. The starting weight
is then at the top in that direction. For its coroot pairing \(m\),
applying the corresponding raising divided power after the lowering
divided power of degree \(l\) acts there by \(\binom ml\).
Add the downward steps for \(0\le l\le m\bmod 7\), for which this
binomial coefficient is nonzero. Repeat the orbit and lowering
operations until 27 distinct weights have appeared or the set stops
growing. The surviving highest weights and forced dominant weights
are exactly
\[
\begin{array}{c|l}
(0,0)&(0,0)\\
(1,0)&(0,0),(1,0)\\
(0,1)&(0,0),(1,0),(0,1)\\
(2,0)&(0,0),(1,0),(0,1),(2,0).
\end{array}
\]
The first three modules have dimensions \(1,7,14\). The last contains
all short roots as weights and also twice each short root, up to
the common twist. The semisimple part of \(W\) belongs to a maximal
torus over the algebraic closure. The unipotent part does not change
the characteristic polynomial. Nonzero weights have orbit size six
or twelve, so a module of dimension 26 has zero-weight multiplicity
at least two. The trivial line supplies a third eigenvalue one.
If a short-root weight takes a value \(\lambda\) with \(\lambda^2\ne1\),
then \(\lambda^2\) is an additional common root for \(W,W^2\).
Otherwise the six doubled short roots all take value one. Either
case contradicts the common degree in condition~3.
\end{proof}

\section{Rational points and the finite range}\label{sec:f4points}

\subsection{Simultaneous nonvanishing in each characteristic}

\noindent\textbf{Proposition 5.}
Let \(p\ge5\). If \(p\ne7\) and \(q>100000\), or if \(p=7\) and
\(q>1000000\), then the Curve Lemma admits an \(\mathbb F_q\)-point
satisfying all conditions of Proposition~4.

\begin{proof}
The main issue is that the required minors must remain nonzero
as functions in each residue characteristic. We describe the
integer calculation that deals with all \(p>7\) at once.
Use the points \((t,d)=(0,8),(2,1)\) modulo eleven and five,
respectively, to select rows and words. These selections do not require
the order tests in the two residue fields. Indeed \(W^{28}=I\) at
\((t,d)=(2,1)\) modulo five. We use a point over \(\F_{25}\) below
to prove nonvanishing in characteristic five. For the order tests
on our two integer fibres, return to the ring
\(A_a=\mathbb Z[s]/(s^2-128g(a))\), \(a=0,2\), for the determinants.

At each selection point take the first two independent rows and
columns of \(B\) in increasing order. Start a queue with the pair of
rows and the empty word. Process the rows of each pair in order,
retaining any row that increases the span. If either row is retained,
append the original pair multiplied on the right by \(X\), then by
\(Y\), with the corresponding words. At rank 26 take the pivot
columns of the selected rows. The longest words have lengths eight
and nine respectively. For the compressed determinant flatten the
two-by-two matrices in row order, choosing the first four independent
rows from the words
\[
 \varnothing,\quad101,\quad10101,\quad10101101,\quad1010101101.
\]
Here \(0,1\) denote \(X,Y\), respectively. Use the entry \((0,0)\)
of each of the six differences \(W^j-I\), \(j\in\mathcal M\).

Keep these indices and words fixed. In the integral calculation
use \(m^2X,nY\) from the Curve Lemma, clearing the corresponding
scalar denominators separately for each word. Write \(L_a\) for the
product of the two resulting determinants and the six entries of the
power differences with denominators cleared. Compute norms by replacing
an entry \(b+cs\) with its regular matrix
\(\left(\begin{smallmatrix}b&128g(a)c\\c&b\end{smallmatrix}\right)\).
The integers used are
\[
 N_a=128(a-1)(3a+1)g(a)h(a)\,
       \operatorname{Norm}_{A_a/\mathbb Z}(L_a)
 \quad(a=0,2).
\]
The rational integer preceding the norm occurs just once, outside
the norm. Removing all factors of \(2,3,7\) from
\(\gcd(|N_0|,|N_2|)\) leaves 25. Thus for \(p>7\) at least one
admissible fibre preserves all the chosen nonzero numerators.
A point of this fibre over a quadratic extension suffices for
nonvanishing on the geometric curve.

For five and seven use the following table, with
\(\alpha^2=\alpha+3\) over \(\mathbb F_5\). Use the same indices for
rows and columns, with exterior-square coordinates in lexicographic
order. Take the empty word, \(101,10101,1010101101\), and compute
the determinant of their flattened compressions.
\[
\begin{array}{c|c|c|c|c}
\text{field}&(t,d)&\text{indices}&\det&\operatorname{tr}W\\ \hline
\mathbb F_{25}&(2\alpha,1+4\alpha)&0,1&1&3\alpha\\
\mathbb F_7&(4,2)&0,2&1&2
\end{array}
\]
All six matrix differences are nonzero at both points. Choose
one nonzero entry from each. Starting with the two rows and adding
to the current span its images under the two generators, the
successive dimensions at both points are
\(2,4,6,8,12,16,22,25,26\). Thus length eight suffices.
These points prove the required nonvanishing. The case \(q=5\)
itself follows from \cite[Theorem 5]{Pi}.

\subsection{Degree bounds and point counts}

With the weights and common denominators of the Curve Lemma, the
weights of the numerators of \(Z,W\) are at most \(53,121\).
For \(B\) one can take the denominator \(m^4(m^2n)^6\) and bound
the numerator weight by 394. The three contributions are
\[
\begin{array}{l|l}
\text{minor of 26 row images of length at most ten}&26(394+380)\\
\text{determinant of four compressions}&4(788+380)\\
\text{six word-power differences}&121(8+12+13+18+21+28).
\end{array}
\]
Their sum is 36896. Nonvanishing of the compression determinant
itself ensures independence of both the chosen rows and the chosen
columns.

In characteristic seven the characteristic polynomials of \(W,W^2\)
have at least three common unit roots counted with multiplicity.
Indeed the minimal module has two zero weights and the trivial
line contributes one more. At the point over \(\mathbb F_7\) the
common degree is exactly three. Write coefficient rows in increasing
order of degree. Take the 27 shifts \(T^j\chi_W\) and the first 24
shifts \(T^j\chi_{W^2}\), both starting at \(j=0\). On columns of
degrees 3 through 53 their determinant is four at this point.
This gives a minor of order 51 in the Sylvester matrix of order 54.
Clearing each coefficient row homogeneously, its determinant has
weight at most \(27^2(121+242)=264627\).

The discriminant of the sextic in the Curve Lemma has no prime
divisors outside \(2,3,7\). In characteristic seven the right hand
side is a nonzero multiple of \((t-2)^3(t-3)^3\), still a nonsquare.
The smooth projective model has genus two away from seven, and genus
zero at seven, as one sees by replacing \(s\) by \(s/((t-2)(t-3))\).
The Hasse--Weil lower bound is therefore \(q+1-4\sqrt q\).
We discard at most two points at infinity and the fibres above
fourteen forbidden values, at most thirty points altogether.
The quadratic norm of a nonzero numerator of weight \(r\) has degree
at most \(2r\). If both points of a fibre are zeros, the norm has
at least a double zero there. Thus at most \(2r\) geometric points
are lost, the two singularities at seven having already been excluded.

The trace function \(9t^2+3+4/(3(t-1))\) has degree three on the
parameter line. Each value eliminates at most six points. The union
of the proper subfields has size less than \(2\sqrt q\). Hence it is
enough to have
\[
 q+1>30+16\sqrt q+2(36896+264627\,\mathbf 1_{p=7}).
\]
The difference is positive at the stated thresholds and increases
thereafter. This proves Proposition~5.
\end{proof}

\subsection{A finite verification over the remaining fields}

The certificates specify parameters from which all matrices can
be recovered. Section~4 handles eleven independently. The complete
remaining range for Proposition~4 is
\begin{center}\small
\begin{tabular}{@{}p{.34\linewidth}rp{.45\linewidth}@{}}
\toprule
Condition & Fields & Input\\\midrule
\(13\le p\le100000,\ f=1\)&9587&The triple \(p,t,d\)\\
\(p\ge5,\ f>1\), up to the applicable threshold&86&
\(p,f\), a monic modulus in ascending order, \(t,d\) and check values\\
\bottomrule
\end{tabular}
\end{center}
Sieve the integers by primes through the square root of the upper
bound. For each prime start its extension list at \(p^2\), multiplying
by \(p\) up to the applicable bound. At seven the exponents are
exactly two through seven. Check irreducibility of each modulus and
use its power basis. First test the curve equation and all forbidden
values, then the matrix identities, the least Frobenius period of
the trace of the same pair, and the conditions of Proposition~4.

With restriction of scalars the required prime-field rank of \(B\)
is \(2f\), the dimension of the row span \(26f\). In the compression
test expand each of the four two-by-two matrices together with all
its multiples by the power basis. The prime-field rank must be \(4f\).
Using only four prime-field rows would not give the dimension over
the extension. In characteristic seven a common factor of degree
greater than three over the field of definition would contribute,
by the product of all its Frobenius conjugates, a common degree
greater than \(3f\) after restriction of scalars. The measured
degree is \(3f\). Conversely each of the two zero weights and the
trivial summand supplies a factor \(T-1\) for both polynomials over the
original field. Their common degree there is therefore exactly three.

The two lists have respectively 9587 and 86 distinct fields and
every entry passes. Alternatively the existence calculation can be
repeated without the stored parameters. In each power basis enumerate
abscissae, omit the forbidden values, solve
\[
 d^2=\frac{128g(t)}{81^2(t-1)^2}
\]
and test both signs until one passes. For the first condition of
Proposition~4, close the row span under right multiplication by
both generators. For the compressed span one can likewise close
the span of word matrices starting from the identity, taking images
under compression. Four independent images suffice to stop early.
For instance \((t,d)=(0,1)\) works over \(\mathbb F_{13}\),
and the point of \S7.1 works over \(\mathbb F_{25}\).
Combining these checks with Propositions~3 and~5 and the known
results at five and seven covers all characteristics at least five.

\section{Lattices and word traces in characteristic three}\label{sec:three}

\noindent\textbf{Theorem T.1.} For every \(q=3^f,\ f\ge2\) there exist \(x,y\in F_4(q)\) such that
\[
\langle x,y\rangle=F_4(q),\qquad (|x|,|y|,|xy|)=(2,3,7).
\]

The basis change of Lemma F fails over the 3-adic integers. Moreover, the pairing used to split off a trivial summand vanishes modulo three. We first prove a trace criterion on a 25-dimensional subquotient of the standard module. We then construct a lattice adapted to explicit calculations and conjugate the pair into the standard integral model of the split group. The two reductions have identical word traces. This lets us select points on one lattice and use weights on the other to exclude proper subgroups.

\subsection{The trace pairing on the standard module}

Write \(k=\mathbb F_q\). Operators act on columns and products are in the indicated order. Number the coordinates of the 27-dimensional representation in the Root Lemma from zero. Put \(v=-e_{12}+e_{13}+e_{14}\) with \(e_i\) the coordinate columns. Each of the four simple root matrices and their transposes satisfies \(A v=0\). Thus \(v\) and \(v^\top\) are an invariant vector and functional. As \(v^\top v=3\) vanishes in \(k\), we have
\[
0\subset kv\subset\ker v^\top\subset k^{27},\qquad V=\ker v^\top/kv.
\]
The two outer factors are trivial of dimension one. Over the algebraic closure, the weights on \(V\) are the 24 short roots and zero, each once. Thus \(\dim V=25\).

Suppose \(x,y\in F_4(k)\) satisfy \(x^2=y^3=(xy)^7=1\), with \(z=xy\) having characteristic polynomial
\[
\chi_z(T)=(T-1)^3\Phi_7(T)^4
\]
in dimension 27. Put
\[
\begin{aligned}
P_z&=\sum_{i=0}^6 z^i,& D&=(x-I)P_z(x-I),\\
w&=xyxy^2,&\mathcal M&=\{8,12,13,18,21,28\}.
\end{aligned}
\]
On \(V\), \(z\) is semisimple with 1 of multiplicity \(3-2=1\). Thus \(P_z\) has rank one and \(D\) has rank at most one. Both trivial factors are killed by \(D\).

\medskip\noindent\textbf{Lemma T.2.} Under these hypotheses the following three conditions suffice for the conclusion of Theorem T.1.
\begin{enumerate}
\item There are two lists of 25 words \(U_i,V_j\) such that \(A=(\operatorname{tr}_{27}(DU_iV_j))_{i,j=1}^{25}\) is nonsingular.
\item \(k=\mathbb F_3(\operatorname{tr}_{27} w)\).
\item For every \(m\in\mathcal M\) one has \(\operatorname{tr}_{27}(w^m)\ne0\).
\end{enumerate}

\noindent\textit{Proof.}
By additivity along the flag, \(A_{ij}\) is the trace of \(DU_iV_j\) on \(V\). If \(D|_V=0\), then \(A\) vanishes. Thus write \(D|_V\) as a nonzero column times a nonzero row, \(c\ell\). Then
\[
A_{ij}=\ell U_i V_j c=(\ell U_i)(V_j c).
\]
The two sets of vectors are bases of \(V^*\) and \(V\) respectively. The operators \(V_jDU_i\) give a basis of \(\operatorname{End}_k(V)\). Hence \(\Gamma=\langle x,y\rangle\) is absolutely irreducible on \(V\). We have only used \(D\) in the associative algebra.

In the abelianization of \(\Gamma\), the order of \(xy\) divides both six and seven. Thus \(xy=1\) and both generators are trivial in the abelianization. So \(\Gamma\) is perfect. Absolute irreducibility in dimension greater than one makes \(\Gamma\) nontrivial. If any of the three orders degenerates, the coprime remaining orders force triviality. Thus the exact orders are two, three and seven.

\subsection{Proper subgroups in characteristic three}

We finish the proof of Lemma T.2 using the Table Lemma, i.e.\ the entries for simple groups over odd fields in Craven \cite[Theorem~1.1, Tables~1 and~7]{Cr}. Perfectness puts \(\Gamma\) in the kernel of any soluble component quotient of a normalizer. Algebraic subgroups are treated over the algebraic closure.

\paragraph{Parabolics.}
The short roots generate the character lattice of \(F_4\), since it equals the root lattice and every long root is a sum of two short ones. Grade the weight spaces by a nonzero cocharacter defining a proper parabolic. At least one short root has nonzero degree, and its opposite also occurs. The parabolic preserves the highest layer, a proper nonzero subspace. This treats all four classes.

\paragraph{Subsystems of full rank.}
Take a common maximal torus \(T\), with squared long-root length two. The Gram determinant of the original simple roots is \(1/4\). Multiply each Cartan determinant by the product of the squared simple-root lengths divided individually by two. The square root of the ratio of the resulting determinant to the original one is the index in the last column.
\[
\begin{array}{lrr}
\text{Subsystem}&\text{Gram determinant}&[X^*(T):\text{subsystem lattice}]\\ \hline
B_4&1&2\\ D_4&4&4\\ A_1C_3&1&2\\ A_2\widetilde A_2&9/4&3
\end{array}
\]
In each of the first three rows there is a nontrivial homomorphism from the character lattice to \(\{\pm1\}\) trivial on the subsystem lattice. The corresponding torus element centralizes the subsystem. It acts by \(1\) on the zero weight of \(V\) and by \(-1\) on some short-root space, contrary to Schur's lemma. This includes the orthogonal group in dimension nine, both eight-dimensional types including triality, and the product of symplectic groups in dimensions six and two.

For the last row the subsystem lattice matrix is singular modulo three. Choose nonzero \(h\in\operatorname{Lie}T\) with \(d\alpha(h)=0\) for all roots of the subsystem. The formula
\[
\operatorname{Ad}(x_\alpha(a))h=h-a\,d\alpha(h)e_\alpha
\]
shows that every subsystem root group fixes \(h\), as does the torus. Hence \(d\rho_V(h)\) commutes with the subsystem group. It vanishes on the zero weight, but the short roots generate the lattice, so some short root \(\beta\) has \(d\beta(h)\ne0\). This nonscalar endomorphism deals with both the split and unitary products.

\paragraph{Other positive-dimensional cases.}
If \(\Gamma\) lies in \(A_1G_2\), the connected product acts irreducibly on \(V\). Any positive-dimensional subtorus conjugated into \(T\) has a nontrivial short-root weight, so both factors act nontrivially. Pull back to the simply connected product. Its simple module is an outer tensor product with dimensions necessarily \(5\cdot5\). In characteristic three the restricted weights of \(\mathrm{SL}_2\) are \(0,1,2\), giving the zeroth, first and second symmetric powers of the natural module. By Steinberg's tensor product theorem \cite[II.3.17]{Jan}, the dimension of any rational simple module is a product of numbers in \(1,2,3\) and cannot be five. The individual adjoint \(A_1\) and \(G_2\) cases require respectively characteristic at least thirteen and characteristic seven.

\paragraph{Subfields and finite exceptions.}
The representation of the Root Lemma is defined over the prime field. A conjugate subfield group containing \(\Gamma\) would force the trace of \(w\) into that proper subfield, contradicting (2). The 3-local case requires characteristic at least five. The projective linear groups of degree two with parameters 17 and 25 have orders prime to seven. For the remaining finite exceptions, even retaining all of
\[
\,{}^3D_4(2),\mathrm{PSL}_2(8),\mathrm{PSL}_2(13),\mathrm{PSL}_2(27)
\]
the Table Lemma forces the order of \(w\) to divide some \(m\in\mathcal M\). The identity in dimension 27 has trace zero in characteristic three, contradicting (3). This proves Lemma T.2. \(\square\)

\subsection{An invariant lattice over the 3-adic curve}

Let \(K/\mathbb Q_3\) be the unramified extension with residue field \(k\) and integer ring \(\mathcal O_K\). In the characteristic-zero formulae of the Curve Lemma, substitute \(r=3t\). This gives nonconstant reductions of the sextics and the word trace:
\[
\begin{aligned}g_*(r)&=g(r/3)=r^6-10r^5+39r^4-80r^3+111r^2-110r+41,\\h_*(r)&=h(r/3)=r^6-16r^5+87r^4-148r^3-245r^2+1172r-1187,\\s^2&=128g_*(r),\qquad d=\frac{s}{27(r-3)},\\\operatorname{tr}_{27}(XYXY^2)&=r^2+3+\frac4{r-3}.\end{aligned}
\]

Write bars for reduction. The polynomial \(\bar g_*=r^6-r^5+r^3+r+2\) is coprime to its derivative \(r^4+1\). Hence the smooth completion \(C\) of \(s^2=128\bar g_*(r)\) is geometrically irreducible. Its double cover \(C\to\mathbb P^1_r\) has six geometric branch points, so Riemann--Hurwitz gives genus two. For \(u(r)+s v(r)\) put
\[
\mathrm{wt}(u+sv)=\max(\deg u,3+\deg v),\qquad \deg0=-\infty.
\]
Eliminating \(s^2\) by the curve equation does not raise the weight.

\medskip\noindent\textbf{Lemma T.3.}
There is a nonzero polynomial \(\Delta\in\mathbb F_3[r]\) of degree at most 478 with the following property. For any affine point \((r_0,s_0)\in C(k)\) with \(s_0\Delta(r_0)\ne0\) and any integral lift \(r\) of \(r_0\) there is a unique integral lift \(s\) of the second coordinate satisfying the characteristic-zero equation. The matrices \(X,Y\) of the Curve Lemma preserve a common full lattice in \(K^{27}\). Their reductions \(X_*,Y_*\) on this lattice are specializations of rational matrices on the curve at \((r_0,s_0)\). With one denominator per matrix, the weights of numerator entries and denominator are bounded by 190 and 152 respectively for the two matrices.

\medskip\noindent\textit{Proof.}
The unique lift follows from \(2s_0\ne0\) by Hensel's lemma. We give the finite polynomial calculation of the lattice and its open set, starting from the coefficients of \(M,H\).

\paragraph{Rescaling.}
Let \(J=\operatorname{diag}(1,3,1/3)\) and \(U=\operatorname{diag}(J,3J)\). Put
\[
S=\operatorname{diag}(27U,9U,\wedge^2 U),\qquad M'=U^{-1}MU,\qquad H'=9JHJ.
\]
Then \(S^{-1}XS=X(M')\) and \(S^{-1}YS=Y(H')\). The first assertion follows from functoriality of the exterior square. For the second, the first four blocks of dimension three transform by \(27J,81J,9J,27J\). On the last block the two exterior squares transform in covector coordinates by \(J^{-\top},9J^{-\top}\) and the alternating part of the mixed block by \(3J^{-\top}\). For instance, the entry from the first exterior square into the third three-dimensional block becomes \((9J)^{-1}H^{-1}J^{-\top}=H'^{-1}\). The reverse entry becomes \(-3H'/4\). The other cross terms similarly give \(H'\) and its inverse. The first and last three-dimensional blocks have the same scaling. The transformation on the mixed block commutes with transposition, leaving the diagonal part unchanged.

\paragraph{Clearing denominators.}
For \(a(t)=\sum_i a_it^i\ne0\) put
\[
a(r/3)=3^{\nu(a)}a^\circ(r),\qquad \nu(a)=\min_{a_i\ne0}\{v_3(a_i)-i\}.
\]
Do this separately for the terms of each entry \((a+bd)/c\) of \(M,H\). For each matrix take the least common multiple in \(\mathbb Z[r]\) of its denominators \(c^\circ\), with positive leading coefficient, and multiply by \(r-3\). Call the results \(b_0,c_0\). Put
\[
\begin{aligned}N&=3b_0M',&B&=c_0H',\\e_0&=\det B=\frac{2h_*^2c_0^3}{(r-3)^2g_*},&a_X&=b_0^2,\qquad a_Y=c_0e_0.\end{aligned}
\]
To check the denominators entry by entry, let \(j=(0,1,-1,1,2,0)\). Use \(u=1+j_k-j_i\) for \(M_{ik}\) and \(u=2+j_i+j_k\) for \(H_{ik}\). After multiplying by \(b_0\) or \(c_0\), the two exponents of three are
\[
u+\nu(a)-\nu(c),\qquad u-3+\nu(b)-\nu(c).
\]
Substituting the coefficients and omitting zero terms gives nonnegative exponents in every case. The displayed expression for \(e_0\) follows from \(\det H'=9^3\det H\) and its denominator divides its numerator. Polynomial division also gives
\[
g_*h_*(r-3)(r+1)\mid a_Xa_Y,\qquad (\deg a_X,\deg a_Y)=(32,36),\qquad \overline{a_Xa_Y}\ne0.
\]
Thus \(a_Xa_Y\) already excludes the forbidden values in the Curve Lemma.

The initial numerators are \(Q_X=9a_XX(M')\) and \(Q_Y=9a_YY(H')\). The three blocks of the former are \(-3b_0N,3b_0N,-\wedge^2N\). To obtain the latter, replace the constant one, the form and its inverse in the formula for \(Y\) by \(c_0e_0,e_0 B,c_0^2\operatorname{adj} B\) respectively, and multiply by nine. Since two is a unit in \(\mathcal O_K\), both numerators are integral. Their maximum weights are 36 and 38.

\paragraph{One change of lattice.}
Maintain \(Q_L=9a_L d_0 L_{\rm cur}\) for \(L=X,Y\), where \(L_{\rm cur}\) denotes the current matrix and \(d_0\) starts at one. If both numerators are divisible by nine, the current matrices are integral wherever the denominators are units. Otherwise concatenate the two numerators horizontally and take the largest common power \(3^\kappa\) in the coefficients, with \(\kappa=0\) or \(1\). Solely for choosing the next basis, divide the concatenation by \(3^\kappa\) and reduce modulo three. For its column space over \(\mathbb F_3(C)\) take a set \(I\) of pivot coordinates, \(m=|I|\). Partition the coordinates as \(I,I^c\), writing this space as the graph
\[
\operatorname{im}\begin{pmatrix}I_m\\ E/l\end{pmatrix}.
\]
Lift \(E,l\) using coefficient representatives \(0,1,2\). Apply the same characteristic-zero basis change to both matrices, with
\[
S_1=\begin{pmatrix}I_m&0\\ E/l&3I_{27-m}\end{pmatrix}.
\]
Since the reduced image lies in the graph, the new lower block admits division by three. In detail, write either numerator, \emph{without} dividing by \(3^\kappa\), after reordering both rows and columns, as \(Q=\begin{pmatrix}A&B_1\\C_1&D_1\end{pmatrix}\). Set \(A'=lA+B_1E\). Then
\[
l^2 S_1^{-1}QS_1=\begin{pmatrix}lA'&3l^2B_1\\(l^2C_1+lD_1E-EA')/3&l^2D_1-lEB_1\end{pmatrix}.
\]
The numerator of the lower left block vanishes modulo three. For \(\kappa=1\) this follows from divisibility of the original matrix, for \(\kappa=0\) from the graph equation. Since the coordinate ring is a domain the identity holds there as well as in its fraction field. Update both numerators by the right side and multiply \(d_0\) by \(l^2\).

\paragraph{The six changes.}
Process columns from left to right, eliminating previous pivots. Take the first nonzero coordinate as new pivot, normalize and clear it from the other basis vectors. Use zero-based indices. At step 4 interchange the priorities of coordinates 19 and 20. Finally sort \(I\) and \(I^c\) individually in increasing order. Write each graph entry as \((u+sv)/w\), cancelling the common polynomial factor of the three polynomials, and form the monic least common multiple of all denominators. Take it for \(l\) except at step 3, where we take \emph{twice} this monic polynomial. Compute \(E\) and \(l\) in the reduced coordinate ring before lifting with the specified representatives. The unit factor matters when lifting. Each row uses the basis at the start of its step.
\[
\begin{array}{cclrr}
\text{Step}&\kappa&\text{Pivot coordinates}&\deg l&\max\mathrm{wt}(E)\\\hline
0&0&12,13,17&16&16\\
1&1&0,1,2,3,4,5,9,10,11&31&31\\
2&1&3,4,5&42&45\\
3&1&6,7,8,15,16,17&53&55\\
4&1&12,13,14,18,20&44&49\\
5&1&17,18,19,20,21,22&19&21
\end{array}
\]
For each numerator keep the coordinates on \(1,s\) in
\[
(\mathbb Z/3^{10}\mathbb Z)[r,s]/(s^2-128g_*)
\]
At each step check coefficientwise divisibility by three of the lower left numerator and divide using integer representatives. The temporary division for choosing pivots does not change the stored numerators, so at most one digit is lost per step. After six steps precision is at least modulo \(3^4\) and all coefficients of both numerators are divisible by nine. After division by nine the precision is at least modulo \(3^2\), sufficient for reduction. In each divisibility check the precision exceeds the required exponent, so the calculation proves divisibility of the actual characteristic-zero numerators.

Put
\[
\Delta=\overline{a_Xa_Yd_0},\qquad d_0=\prod_{i=0}^5 l_i^2,\qquad \deg d_0=410.
\]
Each \(\bar l_i\) is nonzero, hence \(\Delta\ne0\) and the degree is at most \(32+36+410=478\). When \(\Delta(r_0)\ne0\) all denominators specialize to units. Both matrices are integral, and their inverses are respectively the matrix itself and its square. This gives the invariant lattice. For \(L=X,Y\) divide the final numerator by nine, reduce and cancel the common factor of all entries with \(\overline{a_Ld_0}\). The denominator degrees are respectively 183 and 146, and the maximum weights including the denominators are 190 and 152. These cancellations bound the weights, but specialization still excludes every zero of \(\Delta\). \(\square\)

\subsection{Reduction in the split group over the prescribed field}

Lemma T.3 gives integral matrices in a general linear group. To use Lemma T.2 we need simultaneous reduction in the standard Chevalley model of the group, controlling the residue field.

\medskip\noindent\textbf{Lemma T.4.}
Let \(L/\mathbb Q_3\) be finite and let \(\mathbf G\) be split, semisimple and simply connected over \(L\). For any relatively compact subgroup \(\Lambda\subset \mathbf G(L)\) there exist a finite totally ramified extension \(L'/L\) and \(g\in\mathbf G(L')\) such that
\[
g\Lambda g^{-1}\subseteq\mathbf G(\mathcal O_{L'}),
\]
where the right side uses the standard Chevalley model.

\medskip\noindent\textit{Proof.}
The compact closure of \(\Lambda\) has bounded orbits on the Bruhat--Tits building. By the fixed point theorem \cite[\S1.1.3]{RTW} it fixes a point. After conjugation the point lies in the standard apartment \(X_*(T)\otimes_{\mathbb Z}\mathbb R\). Denote it by \(z\) and normalize the valuation \(v_L\) to have value group \(\mathbb Z\). By simple connectedness the point stabilizer is generated by the integral torus and the following root groups \cite[Definition~3.1, (3.1), Lemma~4.5]{Rab}:
\[
T(\mathcal O_L),\qquad \{x_\alpha(a)\mid v_L(a)\ge-\lfloor\alpha(z)\rfloor\},\quad\alpha\in\Phi.
\]
The affine root hyperplanes are rational. Choose a rational point \(z'\) in the relatively open facet containing \(z\), preserving all integer parts of root values. Choose \(e\ge1\) with \(\lambda=e z'\in X_*(T)\). For a uniformizer \(\pi\) take \(\pi'^e=\pi\). By Eisenstein, \(L'=L(\pi')\) is totally ramified with \(v_{L'}|_L=e v_L\). Conjugation by \(\lambda(\pi')\) fixes the torus and changes each root parameter to \(\pi'^{\langle\alpha,\lambda\rangle}a\), with valuation
\[
e v_L(a)+\langle\alpha,\lambda\rangle=e\big(v_L(a)+\alpha(z')\big)\ge0.
\]
This carries the entire stabilizer into the integral group. Composing the conjugations proves the lemma. \(\square\)

\paragraph{Similarity of ternary forms.}
We must first put the two elements of Lemma F in the same split group. For the lift of Lemma T.3 diagonalize \(H\) and \(H_0=8J_3/9\) over \(K\), with \(J_3\) the antidiagonal identity. Adjoining at most a square root of a uniformizer makes all diagonal valuations even. Rescale the bases so all coefficients are units. Since the dimension is odd a unit scalar suffices to match the discriminants after reduction. Nondegenerate symmetric forms over an odd finite field are classified by dimension and discriminant. Lift corresponding orthogonal bases and orthogonalize, with all pivots units. Corresponding coefficients now have ratio one modulo the maximal ideal and admit square roots of these ratios by Hensel's lemma. Adjusting the bases gives \(P^\top H_0P=cH\) over a totally ramified extension \(L/K\). By the Curve Lemma \(M^2=I,\ M^\top B_HM=-B_H\). Lemma F now simultaneously conjugates the two elements into \(\mathbf G(L)\) for \(\mathbf G=F_4\).

\paragraph{Reduction of one ordered pair.}
The characteristic-zero representation of dimension 27 is nontrivial with finite central kernel. Since the centre is trivial this is a closed embedding. The stable lattice of Lemma T.3 gives relative compactness, which survives a fixed basis change over \(L\). On local points a closed embedding is a homeomorphism onto a closed subgroup, so the generated subgroup is relatively compact in \(\mathbf G(L)\). Apply Lemma T.4. Since \(L'/L\) and \(L/K\) are totally ramified the final residue field is exactly \(k\). Simultaneous reduction in the standard integral model gives \(x,y\in F_4(k)\) satisfying
\[
x^2=y^3=(xy)^7=1,\qquad\chi_{xy}(T)=(T-1)^3\Phi_7(T)^4
\]
by Lemma F and the Curve Lemma.

The two characteristic-zero pairs are simultaneously conjugate over \(L'\). For every noncommutative polynomial \(B\) with integral coefficients the two traces are therefore the same integral element. Reducing gives
\[
\operatorname{tr}_{27} B(x,y)=\operatorname{tr}_{27} B(X_*,Y_*). \tag{8.1}
\]
This applies to sums such as \(DU_iV_j\) as well as to power words. We need no assertion about the transfer of subspaces or ranks.

\paragraph{Reading the field from a trace.}
By \(\Delta(r_0)\ne0\) we have \(r_0\ne0\). Substitute \(r=3t\) before reducing to obtain
\[
\operatorname{tr}_{27}w=\overline{r^2+3+4/(r-3)}=r_0^2+1/r_0. \tag{8.2}
\]
If this value has Frobenius orbit length \(f\), conjugacy into a smaller field is impossible. Full degree of the coordinate \(r_0\) alone would not suffice. We use the values in (8.2) directly.

\subsection{A point over the field of nine elements and the large fields}

Take \(k=\mathbb F_3(\theta)\) with \(\theta^2=\theta+1\) and \(r_0=\theta,\ s_0=1\). Substitution gives a point on the curve with \(\Delta(r_0)\ne0\). For the rows and columns use the following two ordered lists of 25 words, with 0 and 1 denoting the first and second generators, respectively, and e the empty word. Multiply from left to right.
{\small
\begin{verbatim}
U  e 1 10 101 1010
   1011 10101 10110 101010 101011
   101101 1010101 1010110 1011010 10101101
   10110101 101011010 101011011 101101010 101101011
   1010110101 1010110110 1011010110 10101101010 10101101011
V  e 1 01 101 0101
   1101 10101 01101 010101 110101
   101101 1010101 0110101 0101101 10110101
   10101101 010110101 110110101 010101101 110101101
   1010110101 0110110101 0110101101 01010110101 11010110101
\end{verbatim}
}
By (8.1), evaluating on the computational lattice gives
\[
\begin{aligned}\det A&=2+2\theta,\qquad \operatorname{tr}_{27}w=2\theta,\\\big(\operatorname{tr}_{27}(w^m)\big)_{m\in\mathcal M}&=(2+2\theta,\ 1+2\theta,\ 1+\theta,\ 2+2\theta,\ 2,\ 2)\end{aligned}
\]
in order of increasing \(m\).

Here is a separate mixed-characteristic check of these values. Use \(\theta^2=\theta+1\) to define the unramified lift, and take nine Newton steps starting at one for \(s^2=128g_*(\theta)\) modulo \(3^{288}\). After the initial rescaling in \S8.3 multiply \(9X(M'),9Y(H')\), padding shorter terms with powers of nine to equalize denominators. After taking traces divide entry \(i,j\) by \(9^{14+|U_i|+|V_j|}\) and the trace for power \(m\) by \(9^{5m}\). Both coordinates on \(1,\theta\) are divisible, and the largest divisor is \(9^{140}\), leaving at least eight digits. This checks all 625 traces and the power traces without the six lattice changes.

In \(\mathbb F_3(C)\) take the pairing determinant and six power traces for \(X_*,Y_*\) using these same words. The point over the field of nine elements proves that all seven functions are nonzero. Only the words are fixed. The parameters will be chosen in each \(k\), with no assumption that \(k\) contains the field of nine elements.

Let \(b_X,b_Y\) be the cancelled denominators of Lemma T.3 and \(n_L(U)\) count occurrences of letter \(L\) in \(U\). Each term in the expansion of \(D\) contains at most eight first and six second generators. After padding denominators to \(b_X^8 b_Y^6\), every permutation term of the determinant uses each row word and each column word once. The common denominator is
\[
\prod_{L=X,Y} b_L^{25d_L+\sum_i n_L(U_i)+\sum_j n_L(V_j)},\qquad (d_X,d_Y)=(8,6).
\]
Each list contains 66 first and 101 second letters. Thus the exponents are 332 and 352. The same weight bounds apply to the numerators and denominators, so the numerator of the determinant has weight at most
\[
332\cdot190+352\cdot152=116584\le171000.
\]
The word \(w\) contains two first and three second letters. The product of the six power-trace numerators has weight at most
\[
(2\cdot190+3\cdot152)\sum_{m\in\mathcal M}m=83600\le95000.
\]
We use the looser bounds on the right.

At the two geometric points of \(C\) at infinity the pole orders of \(r,s\) are one and three. A nonzero polynomial function of weight at most \(b\) thus has zero divisor of degree at most \(2b\). Exclude the at most 478 fibres cut out by \(\Delta\) before cancellation, each contributing at most two points, the six points with \(s=0\), and both points at infinity. For the subfield loss, each trace value \(u\) in (8.2) requires
\[
r_0^3-u r_0+1=0,
\]
so it accounts for at most three abscissas and six points. The degrees of proper subfields are proper divisors of \(f\). Their union has size at most
\[
\sum_{i=1}^{\lfloor f/2\rfloor}3^i<2\sqrt q.
\]
By Hasse--Weil (Stichtenoth, \emph{Algebraic Function Fields and Codes}, second edition, Theorem~5.2.3), \(\#C(k)\ge q+1-4\sqrt q\). After all exclusions the number of rational points satisfying Lemma T.2 is at least
\[
q+1-16\sqrt q-2(171000+95000+478)-8.
\]
This is \(4215014\) at \(q=3^{14}\) and increases thereafter. This proves the claim for \(f\ge14\).

\subsection{Individual certificates for exponents two through thirteen}

Put \(k=\mathbb F_3[T]/(\mu)\) and \(\theta=T\bmod\mu\). Digit strings give coefficients in increasing degree, so 221 represents \(2+2T+T^2\). The second column gives the decimal integer \(a\). If \(a=\sum_i a_i3^i\) is its ternary expansion, take \(r_0=\sum_i a_i\theta^i\). The final column gives the value in (8.2).
\[
\begin{array}{rrlll}
f&a&\mu&s_0&\operatorname{tr}_{27} w\\\hline
2&3&221&10&02\\
3&19&1201&010&102\\
4&3&20021&1021&0001\\
5&4&120001&02202&10012\\
6&5&2210201&222202&121011\\
7&3&10200001&1210021&0110002\\
8&6&222012001&21000211&11121002\\
9&4&1122000001&120022010&011212121\\
10&4&21002220001&1021022010&0210101212\\
11&4&102000000001&21100010211&00221212121\\
12&3&2010111000001&202020201011&011111000001\\
13&3&12000000000001&1110002212002&1010000000002
\end{array}
\]
Here are the checks for each certificate.
\begin{enumerate}
\item Check that \(\mu\) is monic of degree \(f\), that \(T^{3^f}=T\bmod\mu\) and that \(\gcd(\mu,T^{3^{f/l}}-T)=1\) for each prime \(l\mid f\). These tests give irreducibility. At \((r_0,s_0)\) verify \(s_0^2=128\bar g_*(r_0)\) and \(s_0\Delta(r_0)\ne0\). Compute \(X_*,Y_*\) by the rational functions of \S8.3.
\item On the computational lattice check the triangle relations, (8.2), and nonvanishing of the six power traces. For the last entry \(u\) check \(u^{3^i}\ne u\) for \(1\le i<f\). The orbit length is the subfield degree, so \(\mathbb F_3(u)=k\).
\item Substitute \(X_*,Y_*\) in \(D\) to obtain \(D_*\). Take its first nonzero entry \(a_{ij}\) in row order, column \(j\) denoted by \(c_*\), and row \(i\) denoted by \(\ell_*\). Check \(a_{ij} D_*=c_*\ell_*\). For any words \(U,V'\) we obtain by (8.1)
\[
\operatorname{tr}_{27}(D U V')=a_{ij}^{-1}(\ell_* U_*)(V'_* c_*).
\]
\item Starting with \(\ell_*\), process rows in insertion order. Multiply on the right by \(X_*,Y_*\) in turn, appending only successors that increase rank. Do the same with \(c_*^\top\) and the transposed matrices, reversing the recorded words to recover left multiplication on columns. Stop each list once it reaches 25, finishing both successors of the current row. Multiply the first list by the transpose of the second and divide by \(a_{ij}\). Select pivot columns of the product, then pivot columns of their transpose, to extract a nonsingular minor.
\end{enumerate}
All twelve rows pass the first three checks. In the fourth each gives rank 25 with both word lengths at most eleven. Over the field of nine elements the two lists have ranks 25 and 26, while the pairing still gives the required minor of order 25. It is the pairing that (8.1) transfers. The rank-one factorization on the computational lattice speeds up these twelve individual checks. The uniform count in \S8.5 uses only trace functions. Lemma T.2 therefore gives one generating pair over each listed field, completing the proof of Theorem T.1. \(\square\)

\section{Proof of Theorem~\ref{main}}

In even characteristic the adjoint module and the order-seven spectrum
give necessity, and Proposition~E.1 gives sufficiency. Over odd fields
\cite[Theorem 5]{Pi} handles \(q=3,5,7\), Proposition~3 handles \(q=11\),
and Theorem~T.1 handles the proper extensions in characteristic three.
Each remaining field either satisfies the strict bound of Proposition~5
or belongs to the finite lists of Section~7. In each case the same ordered
pair passes the subgroup test and the power relations. The observation
in Section~1 gives exact orders. This proves the theorem.

The three arguments use different invariants. In even characteristic
the smooth point over \(\F_8\) selects a unique component. In the other
characteristics except three we use nonvanishing minors on a double
cover. In characteristic three we use traces common to two invariant
lattices. Transporting ranks directly from one reduction to the other
would conflate the ranks in dimensions 25 and 26 over \(\F_9\).

\subsection*{Computational data}
Table~E.A and Appendix~\ref{coefs} specify the even parameters and the
rational family. The accompanying computational material gives the
remaining field elements, word tests and algorithms for replaying the
finite certificates. The subgroup classifications used to interpret
these tests are external inputs. No public repository is presumed.

\subsection*{Acknowledgement}
OpenAI Codex assisted with mathematical exploration, proof development,
code, checks, and preparation of the English text.

\appendix
\section{Rational functions defining the pair}\label{coefs}

In row \(j\) of the polynomial table the first number is \(j\), followed
by the coefficients of \(P_j\) in increasing order of degree. Indented
lines continue the preceding row. Each triple in the arrays means
\[
 [i,j,k]=\frac{P_i(t)+dP_j(t)}{P_k(t)},\qquad
 d=\frac{s}{81(t-1)} .
\]
If an individual denominator vanishes, first pass to the common
denominator as in the proof of the Curve Lemma and only then specialize.

\noindent\textbf{Rows of \(M\)}
{\footnotesize
\begin{verbatim}
[0,0,1] [2,0,3] [4,5,6] [7,8,9] [10,11,9] [12,13,6]
[1,0,14] [15,0,16] [17,18,6] [19,20,21] [22,23,24] [25,26,6]
[0,0,1] [27,28,29] [30,0,16] [31,32,29] [33,34,29] [35,36,24]
[37,8,38] [39,11,38] [40,41,42] [0,0,1] [43,0,3] [44,5,6]
[45,46,47] [48,23,49] [50,51,42] [52,0,14] [53,0,16] [54,18,6]
[55,32,56] [57,34,56] [58,36,49] [0,0,1] [59,28,29] [60,0,16]
\end{verbatim}
}
\noindent\textbf{Rows of \(H\)}
{\footnotesize
\begin{verbatim}
[61,0,62] [63,0,64] [0,0,1]
[63,0,64] [65,0,64] [0,0,1]
[0,0,1] [0,0,1] [66,0,67]
\end{verbatim}
}
\noindent\textbf{Polynomial table}
{\footnotesize
\begin{verbatim}
0   0
1   1
2   -2270 1314 28998 -111078 192942 -174474 77274 -13122
3   -10683 31644 -19845 -35964 63423 -34992 6561
4   34768 1575984 -23961456 141013008 -497347776 1234447776 -2255094432 2992025952
    -2794776048 1768950576 -717091056 167226768 -17006112
5   96147 5099436 -29038257 60011280 -40446378 -49338720 126482958 -117153216
    57572775 -14880348 1594323
6   -3114688 34295424 -155935872 424973952 -764126784 785749248 39004416 -1539088128
    2527402176 -2169224064 1080832896 -294772608 34012224
7   -10810 29334 2106 -87318 105786 -35478 -7290 4374
8   -3969 11988 -5103 -18225 21870 -6561
9   -21366 63288 -39690 -71928 126846 -69984 13122
10  -1912 -14744 77136 -159120 266328 -395928 381024 -186624 34992
11  -1053 -11988 50463 -63666 19683 13122 -6561
12  -264368 3329632 -22386528 111298176 -402777360 1083256416 -2235522240 3532419072
    -4155334992 3512287008 -2048921568 778502016 -172895472 17006112
13  -1008369 5269941 -15667749 55309473 -176536098 364944690 -465161778 360395730
    -157129389 27457785 3720087 -1594323
14  2
15  563 -3924 11997 -19728 17361 -7452 1215
16  -1187 3516 -2205 -3996 7047 -3888 729
17  -1877472 24728976 -140992272 492166368 -1215746496 2217116448 -2945836512
    2762128512 -1756668384 715201488 -167226768 17006112
18  -5191938 28358829 -58476006 39987108 47541006 -124199730 116090334 -57395628
    14880348 -1594323
19  -1700 5148 -300 -19260 38340 -35964 16524 -2916
20  -891 1134 1458 -2430 729
21  -9496 28128 -17640 -31968 56376 -31104 5832
22  16576 -96744 294624 -626184 885168 -736776 314928 -52488
23  17577 -73710 112266 -71442 15309
24  -42732 126576 -79380 -143856 253692 -139968 26244
25  -518896 9954528 -77204016 339051744 -1008982656 2207108736 -3598740576 4293938304
    -3643821936 2120725152 -800232048 175729824 -17006112
26  -832599 11583891 -65069082 197907462 -365981328 432212436 -328509270 155535066
    -41629545 4782969
27  -34768 405792 -1984896 5933952 -12620448 19160064 -19502208 12317184 -4304016
    629856
28  96147 -380943 463401 145071 -894483 885735 -373977 59049
29  192294 -761886 926802 290142 -1788966 1771470 -747954 118098
30  -563 2737 -8481 17523 -21357 14499 -5103 729
31  -12464 116064 -436320 1087776 -1933632 2262816 -1609632 629856 -104976
32  -46575 140373 -34749 -269001 255879 72171 -177147 59049
33  -9840 158576 -1053792 3998016 -10336032 19520352 -26391744 24121152 -13891824
    4513968 -629856
34  -16281 143532 -764154 2171448 -3295080 2633148 -931662 0 59049
35  -9200 51780 -198180 573372 -1028700 1074060 -638604 201204 -26244
36  -9639 49734 -102060 107892 -59049 13122
37  10810 -29334 -2106 87318 -105786 35478 7290 -4374
38  7122 -6852 -50328 113724 -34020 -133164 169128 -78732 13122
39  1912 14744 -77136 159120 -266328 395928 -381024 186624 -34992
40  793104 -9988896 67159584 -333894528 1208332080 -3249769248 6706566720
    -10597257216 12466004976 -10536861024 6146764704 -2335506048 518686416 -51018336
41  -3025107 15809823 -47003247 165928419 -529608294 1094834070 -1395485334
    1081187190 -471388167 82373355 11160261 -4782969
42  3114688 -28066048 78000960 -10215936 -553628736 2017426176 -3902883264 3818327040
    667787328 -7502844672 10839821760 -8374565376 3798031680 -952342272 102036672
43  2270 -1314 -28998 111078 -192942 174474 -77274 13122
44  -34768 -1575984 23961456 -141013008 497347776 -1234447776 2255094432 -2992025952
    2794776048 -1768950576 717091056 -167226768 17006112
45  5100 -15444 900 57780 -115020 107892 -49572 8748
46  -2673 3402 4374 -7290 2187
47  9496 -9136 -67104 151632 -45360 -177552 225504 -104976 17496
48  -16576 96744 -294624 626184 -885168 736776 -314928 52488
49  14244 -13704 -100656 227448 -68040 -266328 338256 -157464 26244
50  1556688 -29863584 231612048 -1017155232 3026947968 -6621326208 10796221728
    -12881814912 10931465808 -6362175456 2400696144 -527189472 51018336
51  -2497797 34751673 -195207246 593722386 -1097943984 1296637308 -985527810
    466605198 -124888635 14348907
52  -1
53  -563 3924 -11997 19728 -17361 7452 -1215
54  1877472 -24728976 140992272 -492166368 1215746496 -2217116448 2945836512
    -2762128512 1756668384 -715201488 167226768 -17006112
55  12464 -116064 436320 -1087776 1933632 -2262816 1609632 -629856 104976
56  -64098 125766 391284 -1476468 1329696 892296 -2720628 2230740 -826686 118098
57  9840 -158576 1053792 -3998016 10336032 -19520352 26391744 -24121152 13891824
    -4513968 629856
58  9200 -51780 198180 -573372 1028700 -1074060 638604 -201204 26244
59  34768 -405792 1984896 -5933952 12620448 -19160064 19502208 -12317184 4304016
    -629856
60  563 -2737 8481 -17523 21357 -14499 5103 -729
61  -8 4
62  3
63  4 228 -324 108
64  -81 81
65  88 -120 168 -72
66  1187 -3516 2205 3996 -7047 3888 -729
67  328 -2640 7992 -17280 25272 -19440 5832
\end{verbatim}
}

\end{document}